\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks,hyperfootnotes=false,pdftitle={Curvature Bounds for Unique Equilibrium with Separable Utilities},pdfauthor={Tohid Atashbar}]{hyperref}
\makeatletter\g@addto@macro\UrlBreaks{\do\_}\makeatother
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}{Remark}
\theoremstyle{definition}
\newtheorem{assumption}{Assumption}
\newcommand{\one}{\mathbf{1}}
\newcommand{\prog}[1]{\texttt{\detokenize{#1}}}

\title{Curvature Bounds for Unique Equilibrium with Separable Utilities\thanks{A sequel, \emph{Uniqueness of Equilibrium with Many Goods and One Highly Curved Good: An Explicit Curvature Bound from Bregman Divergences} (\href{https://doi.org/10.5281/zenodo.25167256}{doi:10.5281/zenodo.25167256}), determines the limit, as the number of goods grows, of the frontier for one highly curved good that is studied here for two, three and four goods. This paper is part of a continuing series of studies in game theory and economic theory by the author. Other papers in the series include \emph{Approximate Nash Equilibrium Without Observable Mixing} (\href{https://doi.org/10.5281/zenodo.25175665}{doi:10.5281/zenodo.25175665}); \emph{The Typical Random Game Has Fewer Nash Equilibria Than the Average} (\href{https://doi.org/10.5281/zenodo.25111642}{doi:10.5281/zenodo.25111642}); \emph{Identifying a Deviator in a Coalition} (\href{https://doi.org/10.5281/zenodo.25134285}{doi:10.5281/zenodo.25134285}); \emph{Continuation Resets in Recursive Stochastic Games} (\href{https://doi.org/10.5281/zenodo.25139020}{doi:10.5281/zenodo.25139020}); \emph{Quantitative Verification of Independently Randomised Teams} (\href{https://doi.org/10.5281/zenodo.25139723}{doi:10.5281/zenodo.25139723}); \emph{Finite Private Implementation Is Undecidable} (\href{https://doi.org/10.5281/zenodo.25110340}{doi:10.5281/zenodo.25110340}); \emph{Private Information and the Limits of Coordination} (\href{https://doi.org/10.5281/zenodo.25109693}{doi:10.5281/zenodo.25109693}); \emph{How Many Private Messages Does Coordination Require?} (\href{https://doi.org/10.5281/zenodo.25105024}{doi:10.5281/zenodo.25105024}); \emph{A Finite Certificate for Exact-Equilibrium Nonexistence in Cyclic Quitting Games} (\href{https://doi.org/10.5281/zenodo.25037246}{doi:10.5281/zenodo.25037246}), the first of a group of papers on quitting games; \emph{A Doubling Construction that Makes the Lemke--Howson Algorithm Exponential from Every Starting Label on Zero-Sum Games} (\href{https://doi.org/10.5281/zenodo.24636373}{doi:10.5281/zenodo.24636373}); \emph{Pittel's Second-Moment Conjecture for Nearly Balanced Stable Matching Markets Is False} (\href{https://doi.org/10.5281/zenodo.24634627}{doi:10.5281/zenodo.24634627}); and \emph{Linearizing Heterogeneous-Agent Models in Aggregate Shocks} (\href{https://doi.org/10.5281/zenodo.25167769}{doi:10.5281/zenodo.25167769}). The series continues. The current list, with a summary of each paper and links to its programs and archived versions, is at \url{https://github.com/tatashbar/tatashbar/blob/main/REPOSITORIES.md}; for the latest additions see its sections ``Computing equilibria'', ``Information design and coordination'', ``Quitting games'', ``Matching markets'', ``Stochastic games and verification'', ``General equilibrium'', ``Voting and committee elections'' and ``Heterogeneous agents''.}\\[0.6ex] \large A Uniform Bound of Two and Sharp Frontiers for Two and Three Goods}
\author{Tohid Atashbar\thanks{The views expressed in this paper are those of the author and do not necessarily represent the views of the IMF, its Executive Board, or IMF management.}}
\date{Version v1.1, 13 December 2026}

\makeatletter
\renewcommand{\@fnsymbol}[1]{\ensuremath{\ifcase#1\or *\or \dagger\or \ddagger\else\@ctrerr\fi}}
\makeatother
\begin{document}
\maketitle
\begin{abstract}
\noindent We study pure-exchange economies in which every consumer has an additively separable utility with Inada components, and ask how much curvature, measured by Arrow--Pratt relative risk aversion (RRA), each good can carry before multiple equilibria appear. Let $R_g$ bound the RRA of every component for good $g$. With two goods, every economy whose components for good $g$ have RRA at most $R_g$ has a unique equilibrium if $1/R_1+1/R_2\ge1$; conversely, if $1/R_1+1/R_2<1$, any two components attaining the bounds at one point each, completed with logarithms, give an economy with at least three equilibria. At $R_1=R_2=2$ this gives uniqueness for all separable Inada utilities with RRA at most $2$, any number of agents and variable curvature; for CRRA utilities it contains the unshifted case of the theorem of Loi and Matta (2023), who treat a common HARA utility with heterogeneous impatience and thereby answered, for two agents, the question of Toda and Walsh (2017) about RRA between $1$ and $2$. With three goods, the pairwise condition $1/R_g+1/R_h\ge1$ for all $g\neq h$ is again sufficient, and necessary for classes as in the two-good case: under it every equilibrium is regular with index $+1$. The proof uses a separating certificate, a direction-dependent weighting of the Jacobian, whose coefficients we give in closed form. With any number of goods, the uniform bound $R_g\le2$ makes every equilibrium regular with index $+1$ and locally stable under t\^atonnement for all adjustment speeds, and so does the opposite endpoint, one unrestricted good and all others at RRA at most $1$. For CES utilities with RRA in $(1,2]$, which may differ across agents, Codenotti, McCune, Penumatcha and Varadarajan (2005) had shown that the set of equilibria is connected. The pairwise condition stays necessary for every number of goods, but it is not sufficient with four: an economy with bounds $6$ on one good and $1.195$ on three others has an equilibrium of index $-1$ and two further equilibria, which we certify by interval arithmetic. Interior economies derived from a four-good family of limit configurations, checked in exact rational arithmetic, show that for every number of goods from four on the critical common bound on the other goods lies at least $0.27$ percent (one good at $3$) to $0.70$ percent (one good at $6$) inside the pairwise frontier. Throughout, curvature may vary with consumption and across goods and agents; the bounds $R_g$ are common to all agents. The proofs are elementary: an agent-by-agent decomposition of the Jacobian, a correction term that vanishes at equilibrium, and a reduction to extreme endowments.
\end{abstract}


\section{Introduction}
When is a competitive equilibrium unique? Gross substitutability is the classic sufficient condition (Arrow and Hurwicz, 1958; Arrow, Block and Hurwicz, 1959). With additively separable utility it is implied by RRA at most $1$ (Dana, 1993, who also allows infinitely many goods; Hens and Loeffler, 1995; see Toda and Walsh, 2024, Section~3.1). That is restrictive, since calibrations in asset pricing and macroeconomics often use coefficients above $1$. Above $1$, income effects can bend market demand. Mirror-image endowments then generate multiple equilibria, and constant RRA above $2$ is already enough: Gjerstad (1996) and Toda and Walsh (2017) give two-agent, two-good examples. In the economics literature, RRA in $(1,2]$ has been treated under additional restrictions. Chipman (2010) treats two symmetric agents with CES preferences. Geanakoplos and Walsh (2018) obtain uniqueness with identical endowments and nonincreasing absolute risk aversion and, for CRRA utilities with heterogeneous impatience, with endowments ordered by patience (their Propositions~2 and~5, as summarized by Loi and Matta, 2023); Won (2023) assumes bounds on endowment ratios. Loi and Matta study two goods and a HARA Bernoulli function common to all consumers, with heterogeneous impatience. In their 2023 paper uniqueness holds for arbitrary endowments when the curvature parameter $\gamma$ lies in $(1,I/(I-1)]$, where $I$ is the number of impatience types; in their 2024 paper, with two impatience types, conditions on endowments allow any curvature; and in their 2026 paper they extend the sorting result of Geanakoplos and Walsh (2018) from CRRA to HARA utilities with any number of patience types: uniqueness holds for any curvature above $1$ when more patient types hold weakly more of the first good and weakly less of the second. Gim\'enez (2022) gives offer-curve conditions for uniqueness in two-good, two-agent economies with general (not necessarily separable) preferences. Other routes to uniqueness without gross substitutes include the monotonicity of demand (Mitjushin and Polterovich, 1978; Quah, 1997, 2000) and the general discussion in Mas-Colell (1991). The survey of Toda and Walsh (2024) records the state of knowledge. In computer science, Codenotti, McCune, Penumatcha and Varadarajan (2005, ``CMPV''), building on the convex-programming approach of Codenotti, Pemmaraju and Varadarajan (2005), study CES exchange economies in which trader $i$ has its own exponent $\rho_i$, with any number of goods and arbitrary endowments. When every $\rho_i$ lies in $[-1,0)$, they show that after the change of variables $\sigma_j=\pi_j^{1/2}$ the equilibrium prices with all prices positive are the solutions of a convex feasibility problem (their Section~5 and Proposition~1). This yields polynomial-time algorithms and a connected set of equilibrium prices (``essentially unique'', in their words); together with Gjerstad's examples for $\rho<-1$, it identifies the values of $\rho$ for which the set of equilibria must be connected. Since a CES utility with exponent $\rho$ is, up to a monotone transformation, the separable CRRA utility with coefficient $1-\rho$, the threshold $\rho\ge-1$ (elasticity of substitution at least $1/2$) is exactly RRA at most $2$, and $\rho\ge0$ is RRA at most $1$. As far as we can tell, the economics papers above do not cite these results.

This paper asks a sharper question: \emph{how much curvature can each good carry?} Let $R_g$ be an upper bound on the RRA of every agent's component for good $g$. Our results are as follows.

\begin{itemize}
\item \textbf{Two goods: a sharp frontier (Theorems~\ref{thm:two} and \ref{thm:nec}, Corollary~\ref{cor:two}).} Every two-good economy whose components for good $g$ have RRA at most $R_g$ has a unique equilibrium if $1/R_1+1/R_2\ge1$; for classes of components that contain $\log$ and are closed under positive scaling, the condition is also necessary. At the symmetric point $R_1=R_2=2$ this bears on a question of Toda and Walsh (2017). For two goods, two agents and CRRA preferences with a common coefficient $\gamma$, they construct three equilibria for every $\gamma>2$, with utility weights and endowments that mirror each other across the two agents; they note that their construction needs $\gamma>2$ and write that, to the best of their knowledge, whether multiple equilibria are possible when $1<\gamma\le2$ is unknown (Remark~1 in the numbering of Loi and Matta, 2023). Toda and Walsh (2024, Section~3.2) restate it as ``are multiple equilibria possible with CRRA utility and two agents/goods if $1<\mathrm{RRA}\le2$?'' Loi and Matta (2023, Theorem~1 and Corollary~10) answered it negatively: for utilities $u_H(x)+\beta_iu_H(y)$ with a HARA function $u_H$ common to all consumers, uniqueness holds when $\gamma\in(1,I/(I-1)]$, where $I$ is the number of impatience types (Toda and Walsh, 2024, Section~3.2, describe $I$ as the number of agents); with two agents this is $\gamma\in(1,2]$. For separable utilities with Inada components the answer is negative for any number of agents, any endowments and curvature that varies with consumption, and the bound $2$ cannot be raised even at a single consumption level (using the offending component, or a CRRA-$2$ component, for the other good). Sufficiency holds for any number of agents and any endowments, with RRA varying with consumption and across agents. Necessity is pointwise. Suppose one component for good $1$ has RRA $s$ at one consumption level, and one component for good $2$ has RRA $r$ at one level, with $1/r+1/s<1$. Then a two-agent economy built from these two components and logarithms has at least three equilibria. The familiar threshold $2$ is the symmetric point of this conjugate-exponent frontier.
\item \textbf{Many goods, uniform bound (Theorem~\ref{thm:main}).} If every component has RRA at most $2$, then for any number of goods and agents and any endowments, every equilibrium is regular with index $+1$, and the equilibrium is unique.
\item \textbf{Many goods, one unrestricted good (Theorem~\ref{thm:onefree}).} If every component for every good except one has RRA at most $1$, the equilibrium is unique, whatever the curvature of the remaining good. This is the other endpoint, $(R_1,R_2)=(\infty,1)$, of the two-good frontier, and it holds for any number of goods.
\item \textbf{Three goods: a sharp frontier (Theorem~\ref{thm:three}).} The pairwise condition $1/R_g+1/R_h\ge1$ for all $g\neq h$ is necessary for any number of goods (Proposition~\ref{prop:pairnec}), for classes as in Corollary~\ref{cor:two}. With three goods it is also sufficient: every equilibrium is regular with index $+1$ and locally stable for all speeds. Positive definiteness of the Jacobian's symmetric part can fail in this case, so the proof uses a direction-dependent weighting $z(y)$ of the quadratic form, with an explicit closed form.
\item \textbf{Four or more goods (Proposition~\ref{prop:counter}).} The pairwise condition is not sufficient. A four-good economy with bounds $(6,1.195,1.195,1.195)$ has an equilibrium of index $-1$ and two further equilibria of index $+1$, certified by interval arithmetic. Given bound $p$ on one good, let $q^*(p,n)$ be the critical common bound on the others (Section~\ref{sec:specific}). Interior economies checked in exact rational arithmetic give $q^*(3,n)<1.4959074$, $q^*(4,n)<1.3266116$ and $q^*(6,n)<1.1914903$ for every $n\ge4$, against $1.5$, $1.3333$ and $1.2$ on the pairwise frontier. They come from a family of limit configurations whose own thresholds, computed in high-precision arithmetic, are about $1.495905$, $1.326610$ and $1.191488$. We do not have a closed form for $q^*$. A sequel (Atashbar, 2026) shows that $q^*(p,n)$ is nonincreasing in $n$ and converges, as $n\to\infty$, to an explicit limit $q_\infty(p)$, the unique solution in $[1,p/(p-1)]$ of $1/p+1/q-1=(1/q-1/p)(q-1)^{p/(p-2)}$ for $p>2$; that the bound $q_\infty(p)$ on the other goods gives uniqueness for every number of goods; and, by a computer-assisted proof, that $q^*(3,4)\ge1.4958$ and $q^*(6,4)\ge1.19148$.
\item \textbf{Stability and monotonicity (Corollary~\ref{cor:stab}, Proposition~\ref{prop:cpy}).} In each uniqueness theorem, local t\^atonnement stability holds for every choice of positive speeds. Under the uniform bound, own-price demand is downward sloping wherever excess demand is nonnegative, at every price.
\end{itemize}

\paragraph{Relation to the literature.} For CES utilities with exponents $\rho_i\in[-1,0)$, that is, RRA in $(1,2]$ that is constant across goods but may differ across agents, with any number of goods and arbitrary endowments, the connectedness of the set of equilibria and its polynomial-time computation are due to CMPV (their Section~5). Relative to CMPV, this paper does the following:
\begin{itemize}
\item it allows any separable utility with Inada components, with RRA that varies with consumption, differs across goods within an agent (CMPV already allow it to differ across agents), and mixes values below and above $1$ (CMPV's convex formulation requires every $\rho_i$ in $[-1,0)$);
\item it proves regularity and index $+1$, so the equilibrium is unique, not only the equilibrium set connected, and locally stable;
\item it proves sharp necessity, pointwise and good by good;
\item it determines the good-specific frontier exactly for two and three goods, and shows that with four goods the pairwise condition is no longer sufficient.
\end{itemize}
The method also differs. We use an elementary Jacobian decomposition and the index theorem (Dierker, 1972; Varian, 1975), rather than a convex program. Wang (2026) also derives uniqueness from local stability of every equilibrium, for economies with many dated commodities and patient consumers. What is specific here is a correction term that vanishes at every equilibrium, combined with a reduction of each agent to extreme endowments.

Theorem~\ref{thm:two} at $R_1=R_2=2$ contains the CRRA case ($b=0$) of Theorem~1 of Loi and Matta (2023): their utilities are then separable with Inada components of RRA $\gamma\le I/(I-1)\le2$, and their endowments are arbitrary. It does not contain their shifted case $b>0$, in which the Inada condition fails, so that corner equilibria are possible (Remark~\ref{rem:corner}); and their theorem does not contain ours, which allows components that differ across goods and agents and curvature that varies with consumption. The sorting results of Geanakoplos and Walsh (2018) and Loi and Matta (2026) allow any curvature above $1$ but restrict how endowments relate to patience; ours restrict curvature but allow arbitrary endowments. Our results also differ from the monotone-demand approach of Mitjushin and Polterovich (1978), a result that the title of Dana (1995) also credits to Milleron. For separable utilities their curvature coefficient $-x\cdot D^2U(x)\,x/x\cdot DU(x)$ is a weighted average of the component RRAs, with weights $u_g'(x_g)x_g$, so their condition holds whenever every component has RRA below $4$. It makes individual demand monotone at fixed income and therefore gives uniqueness with collinear endowments up to RRA $4$ (Toda and Walsh, 2024, Section~3.1), above our bound; Dana (1995) extends it to tradeable endowments in finance economies. So with collinear endowments uniqueness for RRA below $4$ was known. For endowments that are not collinear, the bound $2$ was known for CES utilities in the weaker form of a connected set of equilibria (CMPV) and, with two goods, for the utilities of Chipman (2010) and Loi and Matta (2023); Theorem~\ref{thm:main} gives uniqueness for all separable Inada utilities with RRA at most $2$, and the examples of Section~\ref{sec:two} show that $2$ cannot be raised for such endowments. Quah (1997, 2000) develops the monotonicity approach further, through conditions on the distribution of preferences and of income.

\section{Model}
There are goods $g=1,\dots,n$ ($n\ge2$), prices $p\in\mathbb R^n_{++}$, and agents $i=1,\dots,I$.

\begin{assumption}\label{A1}
Agent $i$ has utility $U_i(x)=\sum_{g}u_{ig}(x_g)$. Each $u_{ig}$ is $C^2$ on $(0,\infty)$ with $u_{ig}'>0$, $u_{ig}''<0$ and $u_{ig}'(0^+)=\infty$. Endowments satisfy $\omega_i\in\mathbb R^n_+\setminus\{0\}$ and $\sum_i\omega_i\gg0$.
\end{assumption}

Components may be unbounded below at $0$ (for example $\log x$ or $-1/x$). Write $r_{ig}(x)=-xu_{ig}''(x)/u_{ig}'(x)>0$ for the RRA of component $u_{ig}$, and
\[
R_g=\sup_{i,\;x>0}r_{ig}(x)\in(0,\infty]
\]
for the bound on the RRA of the components for good $g$, with the convention $1/\infty=0$. At prices $p$, let $x_i(p)$ be agent $i$'s demand, and define
\[
e_{ig}=p_gx_{ig},\qquad a_{ig}=\frac{e_{ig}}{r_{ig}(x_{ig})}>0,\qquad A_i=\sum_g a_{ig},\qquad T_{ig}=p_g(x_{ig}-\omega_{ig}).
\]
Thus $e_i$ is the expenditure vector, $T_i$ the vector of net-trade values ($\sum_gT_{ig}=0$), and $a_{ig}$ is expenditure on good $g$ divided by its curvature. Let $D=\mathrm{diag}(p)$, $E_i=\sum_ge_{ig}=p\cdot\omega_i$ and $z(p)=\sum_i(x_i(p)-\omega_i)$.

\begin{lemma}[Excess demand]\label{lem:z}
Under Assumption~\ref{A1}:
\begin{enumerate}
\item[(a)] demand is interior and $C^1$ on $\mathbb R^n_{++}$. Excess demand $z$ is homogeneous of degree $0$, satisfies Walras's law $p\cdot z(p)=0$, and is bounded below by $-\sum_i\omega_i$;
\item[(b)] if $p^k\to\bar p\neq0$ with $\bar p_g=0$ for some $g$, then $\|z(p^k)\|\to\infty$;
\item[(c)] the set of normalized equilibrium prices is compact. If every equilibrium is regular, the set is finite and the indices $\operatorname{sgn}\det(-D_{\hat p}\hat z)$ sum to $+1$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Every agent has positive wealth at $p\gg0$. Demand exists: extended to $[0,\infty)$ with values in $[-\infty,\infty)$, each $u_{ig}$ is upper semicontinuous, so $U_i$ attains its maximum on the compact budget set; since wealth is positive, the maximizer has a positive coordinate, and then $u_{ig}'(0^+)=\infty$ rules out a zero coordinate. So demand is interior, and it solves $u_{ig}'(x_{g})=\mu_ip_g$ together with the budget. The Jacobian of this system in $(x_i,\mu_i)$ is nonsingular because $u''_{ig}<0$, so the implicit function theorem gives $C^1$ demand. The remaining properties are standard.

(b) Pick $h$ with $\bar p_h>0$ and an agent $i$ with $\omega_{ih}>0$, so that $p^k\cdot\omega_i\to\bar p\cdot\omega_i>0$. Suppose, for a contradiction, that $x_i(p^k)$ stays bounded along a subsequence, say $x_{ig}(p^k)\le B$ for all $g$. Take a good $g$ with $\bar p_g=0$. Then $\mu_i^k=u_{ig}'(x_{ig})/p^k_g\ge u_{ig}'(B)/p^k_g\to\infty$. Hence $u'_{ih}(x_{ih})=\mu^k_ip^k_h\to\infty$, and so $x_{ih}\to0$, for every good $h$ with $\bar p_h>0$. Expenditure $\sum_hp^k_hx_{ih}$ then tends to $0$: goods with $\bar p_h>0$ contribute $p^k_hx_{ih}\to0$, and the others have bounded $x_{ih}$ and $p^k_h\to0$. This contradicts the budget, which equals $p^k\cdot\omega_i\to\bar p\cdot\omega_i>0$. So $\|x_i(p^k)\|\to\infty$, and since $z\ge-\sum_i\omega_i$, $\|z(p^k)\|\to\infty$. The argument uses only the first-order conditions at interior points, so components that are unbounded below at $0$ cause no difficulty; no assumption on the boundary values of $u_{ig}$ is needed.

(c) By (b) and continuity, equilibria in the price simplex stay away from its boundary. The equilibrium set is therefore closed and bounded away from the boundary, hence compact. Regular equilibria are isolated, so a compact set of them is finite. The index theorem for regular economies (Dierker, 1972; Varian, 1975; Mas-Colell, Whinston and Green, 1995, Section~17.D) then gives the sum $+1$; it needs only that $z$ be $C^1$, homogeneous of degree $0$, bounded below, satisfy Walras's law and have property (b), and the index $(-1)^{n-1}\operatorname{sgn}\det D_{\hat p}\hat z$ used there equals $\operatorname{sgn}\det(-D_{\hat p}\hat z)$.
\end{proof}

We also use a standard consequence of the index theorem.

\begin{lemma}\label{lem:minus}
If an economy satisfying Assumption~\ref{A1} has a regular equilibrium of index $-1$, then it has at least two equilibria, and every regular economy obtained by a sufficiently small perturbation of the endowments has at least three.
\end{lemma}
\begin{proof}
Let $p^*$ be the equilibrium of index $-1$. By the implicit function theorem, every economy with endowments close to $\omega$ has exactly one equilibrium in a small neighbourhood $N$ of $p^*$, and its index is $-1$. For a nearby regular economy the indices sum to $+1$ (Lemma~\ref{lem:z}(c)), so it has at least two equilibria of index $+1$ outside $N$. Regular economies have full measure among interior endowment profiles (Debreu's theorem; Mas-Colell, Whinston and Green, 1995, Section~17.D; it needs only that excess demand be $C^1$ in prices and endowments, which holds here because demand is $C^1$ in prices and wealth), and interior profiles meet every neighbourhood of $\omega$, even when $\omega$ lies on the boundary of $\mathbb R^{nI}_+$, as in our examples with single-good endowments; so regular economies exist arbitrarily close to $\omega$. Now suppose the original economy had no equilibrium besides $p^*$. The estimate in Lemma~\ref{lem:z}(b) is uniform for endowments near $\omega$: in its proof, $p^k\cdot\omega^k_i$ stays bounded away from $0$ when $\omega^k_i\to\omega_i$, and the contradiction is reached in the same way. Hence equilibria of nearby economies stay in a compact subset of the open simplex, the equilibrium correspondence is upper hemicontinuous at $\omega$, and every equilibrium of a sufficiently near economy lies in $N$. This is a contradiction.
\end{proof}

\section{The Jacobian}
\begin{lemma}\label{lem:jac}
At every $p\gg0$, $D\,Dz(p)\,D=-K(p)$, where
\[
K=\sum_i K_i,\qquad K_i=\mathrm{diag}(a_i)-\frac{a_ia_i^\top}{A_i}+\frac{a_iT_i^\top}{A_i}.
\]
Moreover $K\one=0$, and $\one^\top K=\sum_iT_i^\top=(p\circ z)^\top$, which vanishes at an equilibrium.
\end{lemma}
\begin{proof}
Fix $i$ and drop the index. The first-order conditions are $u_g'(x_g)=\mu p_g$. Write $\ell=d\log\mu$ and $\pi_h=d\log p_h$. Differentiating gives $u_g''dx_g=\mu p_g(\ell+\pi_g)$, so $p_gdx_g=-a_g(\ell+\pi_g)$. The budget $\sum_gp_g(x_g-\omega_g)=0$ gives $\sum_gp_gdx_g=-\sum_gT_g\pi_g$. Hence $A\ell=\sum_h(T_h-a_h)\pi_h$, and
\[
p_g\,dx_g=-a_g\pi_g-\frac{a_g}{A}\sum_h(T_h-a_h)\pi_h .
\]
Since $\pi_h=dp_h/p_h$, the coefficient of $dp_h$ multiplied by $p_h$ is $-(K_i)_{gh}$. Summing over agents gives the formula. The row sums vanish because $a_i\cdot\one=A_i$ and $T_i\cdot\one=0$, and the column sums are $\sum_iT_{ih}=p_hz_h$.
\end{proof}

For $y\in\mathbb R^n$,
\begin{equation}\label{eq:Q}
y^\top K_iy=Q_i(y):=\sum_ga_{ig}y_g^2-\frac{(a_i\cdot y)^2}{A_i}+\frac{(a_i\cdot y)(T_i\cdot y)}{A_i}.
\end{equation}
Throughout, a hat marks a reduced object, in which the row and column of a numeraire good are deleted. With good $1$ as numeraire, $D_{\hat p}\hat z=-\hat D^{-1}\hat K\hat D^{-1}$, so the index of an equilibrium is $\operatorname{sgn}\det\hat K$. At an equilibrium $K\one=0$ and $\one^\top K=0$, so all cofactors of $K$ are equal, and $\det\hat K$ does not depend on the choice of numeraire. The algebra of this section and of Sections~\ref{sec:two} and~\ref{sec:uniform} is also checked symbolically by the program \prog{identities/symbolic_checks.py} (Section~\ref{sec:how}).

\section{Two goods: a sharp frontier}\label{sec:two}
With $n=2$, take good $1$ as numeraire and $y=(0,1)$. Write $w_i=a_{i2}/A_i\in(0,1)$. Formula~\eqref{eq:Q} reads
\begin{equation}\label{eq:K22}
\hat K=K_{22}=-p_2^2\,\frac{\partial z_2}{\partial p_2}=\sum_i w_i\big(a_{i1}+T_{i2}\big).
\end{equation}
A term with $T_{i2}<0$ can be negative, and this is the source of multiplicity. The bounds $R_1,R_2$ are those of Section~2.

\begin{theorem}[Two goods, sufficiency]\label{thm:two}
Let $n=2$ and suppose Assumption~\ref{A1} holds with $1/R_1+1/R_2\ge1$. Then $K_{22}>0$ at every equilibrium. Consequently every equilibrium is regular with index $+1$, and the equilibrium is unique.
\end{theorem}
\begin{proof}
At an equilibrium $\sum_iT_{i2}=0$, so for every constant $c$,
\[
K_{22}=\sum_i\varphi_i,\qquad \varphi_i=w_ia_{i1}+(w_i-c)\,T_{i2}.
\]
Let $\theta_i=p_2\omega_{i2}/E_i\in[0,1]$ be the share of good $2$ in agent $i$'s endowment value. Then $T_{i2}=e_{i2}-\theta_iE_i$, and since $\varphi_i$ is affine in $T_{i2}$, $\varphi_i=\theta_i\varphi_i^{(2)}+(1-\theta_i)\varphi_i^{(1)}$. Here $\varphi_i^{(2)}$ is the value at $T_{i2}=-e_{i1}$ (endowment in good $2$ only), and $\varphi_i^{(1)}$ the value at $T_{i2}=e_{i2}$ (endowment in good $1$ only). Using $w_i=a_{i2}/(a_{i1}+a_{i2})$ and $a_{ig}=e_{ig}/r_{ig}$, a short computation gives
\[
\varphi_i^{(2)}=e_{i1}\Big[c-w_i\Big(1-\frac1{r_{i1}}\Big)\Big],\qquad
\varphi_i^{(1)}=e_{i2}\big[\rho_i-c\big],\qquad \rho_i=\frac{a_{i1}+e_{i2}}{r_{i2}a_{i1}+e_{i2}},
\]
with $r_{ig}$ evaluated at agent $i$'s consumption. Choose
\[
c\in[L,U],\qquad L=\max\{0,1-1/R_1\},\qquad U=\min\{1,1/R_2\}.
\]
This interval is nonempty exactly when $1/R_1+1/R_2\ge1$.

\emph{Endowment in good $2$ only.} Since $1-1/r_{i1}\le L\le c$ and $w_i<1$, we have $\varphi^{(2)}_i\ge e_{i1}c(1-w_i)\ge0$, with strict inequality if $c>0$.

\emph{Endowment in good $1$ only.} If $r_{i2}>1$, then $\rho_i>1/r_{i2}\ge1/R_2\ge c$. If $r_{i2}\le1$, then $\rho_i\ge1\ge c$, with $\rho_i>c$ whenever $c<1$. So $\varphi_i^{(1)}\ge0$, with strict inequality if $c<1$.

If $L<U$, take $c\in(L,U)\subset(0,1)$; then every $\varphi_i>0$. If $L=U\in(0,1)$, both strict inequalities hold as well. If $L=U=0$ (that is, $R_1\le1$ and $R_2=\infty$), take $c=0$. Then $\varphi^{(1)}_i>0$, so $\varphi_i>0$ for every agent with $\theta_i<1$; such an agent exists because the aggregate endowment of good $1$ is positive. If $L=U=1$ (that is, $R_1=\infty$ and $R_2\le1$), take $c=1$. Symmetrically, every agent with $\theta_i>0$ has $\varphi_i>0$. In all cases $K_{22}=\sum_i\varphi_i>0$.

Hence every equilibrium is regular with index $+1$, and by Lemma~\ref{lem:z}(c) there is exactly one.
\end{proof}

The choice $c=\tfrac12$ is the case $R_1=R_2=2$. In that case Theorem~\ref{thm:two} gives a unique equilibrium in every two-good exchange economy whose components are separable Inada functions with RRA at most $2$ everywhere, with any number of agents and any endowments. For CRRA utilities it contains the case $b=0$ of Theorem~1 of Loi and Matta (2023) and extends their range $\gamma\le I/(I-1)$ to $\gamma\le2$ for every number $I\ge2$ of impatience types; their HARA utilities with a shift $b>0$ are not covered (Remark~\ref{rem:corner}). Theorem~\ref{thm:nec} shows that the bound cannot be raised even at one consumption level.

For two agents the frontier also has an exact quantitative form. Suppose agent~$1$ buys the value $S>0$ of good $2$ from agent~$2$, so that $T_{12}=S$, $T_{22}=-S$, $T_{21}=S$, and by~\eqref{eq:K22} $K_{22}=w_1(a_{11}+S)+w_2(a_{21}-S)$. The first term equals $a_{12}(a_{11}+S)/(a_{11}+a_{12})$, which lies between $a_{12}$ and $S$, and $a_{12}=e_{12}/r_{12}\ge T_{12}/R_2=S/R_2$; so it is at least $S\min(1,1/R_2)$. Since $w_2\in(0,1)$, the second term is at least $\min(0,a_{21}-S)$, and $a_{21}\ge T_{21}/R_1=S/R_1$; so it is at least $S\min(0,1/R_1-1)$. Hence
\[
\frac{K_{22}}{S}\ \ge\ \min\Big(1,\frac1{R_1}\Big)+\min\Big(1,\frac1{R_2}\Big)-1 .
\]
For $R_1,R_2\ge1$ the right side is $1/R_1+1/R_2-1$, and it is approached when agent~$1$ owns only good $1$, agent~$2$ owns only good $2$, $r_{12}=R_2$, $r_{21}=R_1$ (or $r_{12}\to\infty$, $r_{21}\to\infty$ if a bound is infinite), $a_{11}/a_{12}\to\infty$ and $a_{22}/a_{21}\to\infty$; this is the limit used in Theorem~\ref{thm:nec}, where $K_{22}/S$ tends to $1/r+1/s-1$ as $\alpha,M\to\infty$. So for $R_1,R_2\ge1$ the infimum of $K_{22}/S$ over two-agent equilibrium configurations (expenditures, RRA values at consumption within the bounds, and endowments that clear markets) is exactly $1/R_1+1/R_2-1$: positive inside the frontier, zero on it, and negative outside it (\prog{two_goods/k22_infimum.py} samples configurations and evaluates the limiting sequence). The bounds are good-specific but common to all agents. This matters: the correction $c\sum_iT_{i2}$ must use one constant for every agent.

\begin{theorem}[Two goods, pointwise necessity]\label{thm:nec}
Let $u$ and $v$ satisfy the conditions of Assumption~\ref{A1}, with $r_u(x_1^*)=s$ and $r_v(x_2^*)=r$ for some $x_1^*,x_2^*>0$, and suppose $1/r+1/s<1$. Then there is a two-good, two-agent economy with an equilibrium of index $-1$ and at least three equilibria. In it, agent~$2$'s component for good~$1$ is $u$, agent~$1$'s component for good~$2$ is $v$, and the other two components are positive multiples of $\log$.
\end{theorem}
\begin{proof}
Let $S=x_1^*$ and $\pi=x_1^*/x_2^*$. Since $1/r+1/s<1$, we can choose $\alpha,M>0$ so large that
\begin{equation}\label{eq:negK}
\frac{\alpha+1}{r\alpha+1}<\frac{M(s-1)}{sM+1};
\end{equation}
as $\alpha,M\to\infty$, the left side tends to $1/r$ and the right side to $1-1/s$.

Agent~$1$ has $U_1=\beta_1\log x_1+v(x_2)$ with $\beta_1=\alpha Sv'(x_2^*)/\pi$, and endowment $((\alpha+1)S,0)$. Agent~$2$ has $U_2=u(x_1)+\beta_2\log x_2$ with $\beta_2=MSu'(x_1^*)$, and endowment $(0,(M+1)S/\pi)$. At prices $p=(1,\pi)$, agent~$1$ demands $(\alpha S,x_2^*)$ and agent~$2$ demands $(x_1^*,MS/\pi)$: the first-order conditions and budgets hold, and both markets clear. So $p$ is an equilibrium at which agent~$2$ consumes $x_1^*$ of good $1$ and agent~$1$ consumes $x_2^*$ of good $2$.

In value terms, $a_1=(\alpha S,S/r)$ with $T_{12}=S$, and $a_2=(S/s,MS)$ with $T_{22}=-S$. By \eqref{eq:K22},
\[
K_{22}=\frac{S(\alpha+1)}{r\alpha+1}-\frac{sM}{sM+1}\Big(S-\frac Ss\Big)
=S\Big[\frac{\alpha+1}{r\alpha+1}-\frac{M(s-1)}{sM+1}\Big]<0 .
\]
So $p$ is a regular equilibrium of index $-1$: as a function of $q=p_2$ (with $p_1=1$), $z_2$ crosses zero upward at $q=\pi$.

\emph{Boundary behaviour.} By Lemma~\ref{lem:z}, $z\ge-c_0\one$ for a constant $c_0$, $\|z\|\to\infty$ as $q\to0$ and as $q\to\infty$ (for $q\to\infty$, by homogeneity, apply Lemma~\ref{lem:z}(b) to $p/q\to(0,1)$), and $z_1=-qz_2$ by Walras's law. As $q\to0$: $z_1=-qz_2\le qc_0\to0$, so $z_1$ stays bounded; hence $|z_2|\to\infty$, and since $z_2\ge-c_0$, $z_2\to+\infty$. As $q\to\infty$: if $z_2$ were large and positive, $z_1=-qz_2$ would be large and negative, which is impossible; so $z_2$ is bounded, $z_1\to+\infty$, and $z_2=-z_1/q<0$ for large $q$. By continuity, $z_2$ has a zero in $(0,\pi)$ and another in $(\pi,\infty)$.
\end{proof}

With $u(x)=-1/x$ ($s=2$), Theorem~\ref{thm:nec} shows that one component with RRA above $2$ at a single point yields at least three equilibria when paired with a CRRA-$2$ component for the other good. The construction needs a companion component, for the other good, whose curvature violates the frontier together with the first. A single high-curvature component paired only with logarithms cannot break uniqueness: if every component except those for one good is logarithmic, then $1/R_1+1/R_2\ge1$ and Theorem~\ref{thm:two} applies.

\begin{corollary}[Two-good characterization]\label{cor:two}
Let $\mathcal V_1$ and $\mathcal V_2$ be classes of functions satisfying the conditions of Assumption~\ref{A1}. Suppose each class contains $\log$ and is closed under positive scaling, and let $R_g=\sup\{r_v(x):v\in\mathcal V_g,\,x>0\}$. Every two-good exchange economy whose components for good $g$ lie in $\mathcal V_g$ has a unique equilibrium if and only if $1/R_1+1/R_2\ge1$. In particular, for a single class $\mathcal V$ used for both goods, uniqueness holds for all economies if and only if every member has RRA at most $2$ everywhere.
\end{corollary}
\begin{proof}
Sufficiency is Theorem~\ref{thm:two}. If $1/R_1+1/R_2<1$, then by the definition of the suprema and the continuity of $(a,b)\mapsto1/a+1/b$ (with $1/\infty=0$) there are $u\in\mathcal V_1$, $v\in\mathcal V_2$ and points at which $1/r_v+1/r_u<1$; apply Theorem~\ref{thm:nec}.
\end{proof}

\paragraph{A numerical illustration.} Let $r_v(x)=1.5+1.5\exp\!\big(-(\log x)^2/(2\cdot0.05^2)\big)$. Then RRA exceeds $2$ exactly for $|\log x|<0.05\sqrt{2\log3}$, that is, for $x$ in about $(0.9286,1.0769)$, and it equals $1.5$ to within $10^{-4}$ outside $[0.8,1.25]$. With $u(x)=-1/x$, $\alpha=4$, $M=20$ and $x_1^*=x_2^*=1$, the economy of Theorem~\ref{thm:nec} has equilibria at $q\approx0.789$, $1$ and $1.253$; the sign changes of $z_2$ around them are certified by interval arithmetic (\prog{two_goods/bump_example.py}). At the outer two, agent~1's curvature at consumption is about $1.6$. A small, local excursion of curvature above $2$, paired with a CRRA-$2$ companion, is therefore enough to break uniqueness.

\section{Many goods: the uniform bound}\label{sec:uniform}
\begin{lemma}[Key inequality]\label{lem:key}
Fix an agent with $r_g\le2$ for all $g$, at prices $p$. For $y\in\mathbb R^n$, let
\[
\tilde Q(y;T)=Q(y;T)-\tfrac12\sum_gT_gy_g^2 .
\]
Then $\tilde Q(y;T)\ge0$ for every net-trade vector $T$ that is feasible for the agent's expenditure $e$, that is, $T=e-p\circ\omega$ with $\omega\ge0$ and $p\cdot\omega=\sum_ge_g$. Moreover, $\tilde Q(y;T)=0$ implies $\sum_ga_gy_g/A=y_k$ for every $k$ with $\omega_k>0$.
\end{lemma}
\begin{proof}
\emph{Shift invariance.} Since $a\cdot\one=A$ and $T\cdot\one=0$, replacing $y$ by $y+s\one$ changes $Q$ by $s\,T\cdot y$ and changes $\tfrac12\sum_gT_gy_g^2$ by the same amount. So $\tilde Q$ is invariant.

\emph{Reduction to extreme points.} Let $E=\sum_ge_g$ and $\theta_k=p_k\omega_k/E$. Then $\theta$ lies in the simplex and $T=\sum_k\theta_kT^{(k)}$, where $T^{(k)}=e-E\delta_k$. Since $\tilde Q$ is affine in $T$, it suffices to treat each $T^{(k)}$. By shift invariance we may take $y_k=0$. Then $T^{(k)}\cdot y=e\cdot y$ and $\sum_gT^{(k)}_gy_g^2=\sum_ge_gy_g^2$, so
\[
\tilde Q=\sum_g\Big(a_g-\frac{e_g}2\Big)y_g^2+\frac{(a\cdot y)(e\cdot y-a\cdot y)}{A}.
\]
Write $e_g=2\rho_ga_g$ with $\rho_g=r_g/2\in(0,1]$, $\varpi_g=a_g/A$ (so $\sum\varpi_g=1$), and $v_g=\varpi_gy_g$. Let $P=\sum_g\rho_gv_g$, $R=\sum_g(1-\rho_g)v_g$ and $V=P+R=a\cdot y/A$. Then
\[
\frac{\tilde Q}{A}=\sum_g(1-\rho_g)\frac{v_g^2}{\varpi_g}+V(2P-V)=\Big[\sum_g(1-\rho_g)\frac{v_g^2}{\varpi_g}-R^2\Big]+P^2 .
\]
Because $1-\rho_g\ge0$ (this is where $r_g\le2$ enters), Cauchy--Schwarz gives
\[
R^2\le\Big(\sum_g(1-\rho_g)\frac{v_g^2}{\varpi_g}\Big)\Big(\sum_g(1-\rho_g)\varpi_g\Big),
\]
and $\sum_g(1-\rho_g)\varpi_g=1-\sum_g\rho_g\varpi_g<1$ because every $\rho_g>0$. Hence the bracket is nonnegative and $\tilde Q\ge0$.

\emph{Equality.} Since $\sum(1-\rho)\varpi<1$, the bracket vanishes only if $\sum_g(1-\rho_g)v_g^2/\varpi_g=0$, that is, $v_g=0$ whenever $\rho_g<1$. Then $R=0$ and $V=P$, and $\tilde Q=0$ forces $P=0$, hence $V=0$, that is, $a\cdot y/A=y_k$ (undoing the shift). Finally, if $\tilde Q(y;T)=0$ with $T=\sum_k\theta_kT^{(k)}$, then every term with $\theta_k>0$ vanishes.
\end{proof}

The equality clause cannot be strengthened to ``$y$ is constant'' agent by agent. With $r=(2,2,1)$ and the endowment concentrated on good $3$, the vector with $y_3=0$, $\varpi_1y_1=-\varpi_2y_2\neq0$ has $\tilde Q=0$. Constancy comes from the aggregate, in the next proof.

\begin{theorem}[Uniform bound]\label{thm:main}
Under Assumption~\ref{A1}, suppose $r_{ig}(x)\le2$ for all $i$, $g$ and $x>0$. Then at every equilibrium $p^*$, $y^\top K(p^*)y>0$ for all $y\notin\mathrm{span}(\one)$. Consequently every equilibrium is regular with index $+1$, and the equilibrium is unique.
\end{theorem}
\begin{proof}
At an equilibrium $\sum_iT_{ig}=0$ for each $g$, so $\sum_i\sum_gT_{ig}y_g^2=0$ and $y^\top Ky=\sum_i\tilde Q_i(y;T_i)\ge0$ by Lemma~\ref{lem:key}. Suppose $y^\top Ky=0$, and let $k^*\in\arg\max_gy_g$. Some agent $i$ has $\omega_{ik^*}>0$, because $\sum_i\omega_i\gg0$. By the equality clause, $\sum_ga_{ig}y_g/A_i=y_{k^*}=\max_gy_g$. Since $a_{ig}>0$ for all $g$, $y$ is constant.

So $\hat K$ has a positive definite symmetric part (embed $\hat y$ as $y$ with $y_1=0$). If $\hat Kv=\lambda v$ with $v\neq0$, then $\mathrm{Re}\,\lambda\,v^*v=\mathrm{Re}(v^*\hat Kv)>0$, so every eigenvalue of $\hat K$ has positive real part; since $\hat K$ is real, its nonreal eigenvalues come in conjugate pairs, and $\det\hat K>0$. Every equilibrium is regular with index $+1$, and by Lemma~\ref{lem:z}(c) there is exactly one.
\end{proof}

\begin{remark}[What is used]
The proof uses $r\le2$ only at the equilibrium allocation; the global bound guarantees this at every candidate equilibrium. The bound is imposed on each component separately. It therefore allows heterogeneous discounting and beliefs in Arrow--Debreu economies, sums of CRRA terms (whose RRA lies between the smallest and largest coefficients), and curvature that oscillates with consumption. Mixed populations, with some agents below and some above RRA $1$, are covered. For CES utilities with positive weights and exponents $\rho_i\in[-1,0)$ that may differ across agents, Theorem~\ref{thm:main} strengthens the connectedness of the set of equilibria shown by CMPV (their Section~5) to uniqueness, with regularity and stability.
\end{remark}

\begin{remark}[Boundary consumption]\label{rem:corner}
The Inada condition at $0$ matters. With HARA components $u'(x)=(x+\zeta)^{-\gamma}$ and a shift $\zeta>0$, as in the shifted case $b>0$ of Loi and Matta (2023), in whose notation the shift is $b\gamma/a$, corner equilibria can occur. For example, take two goods, endowments $(1,0)$ and $(0,1)$, $U_1=H(x)+0.2H(y)$, $U_2=0.2H(x)+H(y)$ and $H'(c)=(c+1)^{-1.5}$. RRA is below $1.5$ everywhere, yet no trade is an equilibrium for every relative price $p_2/p_1$ in $[0.2\cdot2^{1.5},\,2^{-1.5}/0.2]\approx[0.566,1.768]$. This does not contradict Theorem~1 of Loi and Matta (2023), although their class contains these preferences (a common HARA function with patience weights $0.2$ and $5$, after dividing $U_2$ by $0.2$): they derive each consumer's demand from the interior first-order conditions, with no nonnegativity constraint on consumption (their equation~(14) and Appendix~A.1), and their equilibria are the zeros of the resulting excess demand; at every no-trade price of the example that formula prescribes a negative consumption for at least one consumer, so there it is not the excess demand of the economy. Its only zero is at $p_2/p_1=1$ (by symmetry), where it assigns the consumers $(1.2355,-0.2355)$ and $(-0.2355,1.2355)$: their theorem counts one solution with negative consumption, while the economy has a whole interval of equilibrium prices without trade. Lemmas~\ref{lem:jac} and \ref{lem:key} still apply at interior equilibria, so every interior equilibrium of such economies with $\gamma\le2$ is regular with index $+1$.
\end{remark}

\section{Many goods: good-specific bounds}\label{sec:specific}
With $R_g$ as in Section~2, the two-good results suggest the \emph{pairwise condition}
\begin{equation}\label{eq:pair}
\frac1{R_g}+\frac1{R_h}\ge1\qquad\text{for all }g\neq h .
\end{equation}
It says that at most one good, call it $s$, can have $R_s>2$, and then every other good has $R_g\le R_s/(R_s-1)$. The uniform bound $R_g\le2$ is the case without a special good. This section shows four things. Condition~\eqref{eq:pair} is necessary. Its other endpoint, $R_s=\infty$ with $R_g\le1$ for $g\ne s$, is sufficient. With three goods it is sufficient. With four goods it is not, and we bound how far inside it the critical bound lies.

Necessity rests on the following lemma, which adds goods to an economy without changing the sign of $\det\hat K$.

\begin{lemma}[Adding goods with logarithmic components]\label{lem:add}
Consider an economy with goods $1,\dots,n_0$ and $N$ agents, satisfying Assumption~\ref{A1}, with an equilibrium $p^0$ at which every agent's marginal utility of income $\mu_i$ equals $1$. Add $m\ge1$ goods at price $1$, for which every agent has the component $\varepsilon\log x$ and the endowment $\varepsilon>0$. Then $(p^0,1,\dots,1)$ is an equilibrium of the extended economy, and demands for the original goods are unchanged. Let $A_i$ include the added goods ($A_i=A_i^0+m\varepsilon$), let $\sigma=\sum_i1/A_i$, $\beta_g=\sum_ia_{ig}/A_i$ and $\delta_g=\sum_i(T_{ig}-a_{ig})/A_i$ for the original goods $g\ge2$, and let $\hat K_\varepsilon$ be the reduced matrix of the original goods computed with these $A_i$. With good $1$ as numeraire,
\[
\det\hat K_{\mathrm{new}}=\varepsilon^mN^{m-1}\Big[(N-m\varepsilon\sigma)\det\hat K_\varepsilon+m\varepsilon\,\delta^\top\operatorname{adj}(\hat K_\varepsilon)\,\beta\Big],
\]
which equals $\varepsilon^mN^{m-1}(N-m\varepsilon\sigma)\det\big(\hat K_\varepsilon+\tfrac{m\varepsilon}{N-m\varepsilon\sigma}\beta\delta^\top\big)$ (note that $N-m\varepsilon\sigma=\sum_iA_i^0/A_i>0$). In particular, if $p^0$ is regular, then for all sufficiently small $\varepsilon>0$ the equilibrium $(p^0,1,\dots,1)$ is regular with the same index.
\end{lemma}
\begin{proof}
For an added good the first-order condition reads $\varepsilon/x=\mu_i=1$, so every agent demands exactly its endowment $\varepsilon$; the budgets and the other first-order conditions are unchanged, so demands for the original goods are unchanged and all markets clear. For the added goods $a_{ig}=e_{ig}=\varepsilon$ and $T_{ig}=0$. By Lemma~\ref{lem:jac}, with good $1$ as numeraire, $\hat K_{\mathrm{new}}$ has the block $\hat K_\varepsilon$ for the original goods, the block $\Delta=\sum_i(\varepsilon I_m-\varepsilon^2\one\one^\top/A_i)=\varepsilon(NI_m-\varepsilon\sigma\one\one^\top)$ for the added goods, and off-diagonal blocks $-\varepsilon\beta\one^\top$ (rows of original goods) and $\varepsilon\one\delta^\top$ (rows of added goods). Here $\det\Delta=\varepsilon^mN^{m-1}(N-m\varepsilon\sigma)$ and, when this is nonzero, $\one^\top\Delta^{-1}\one=m/(\varepsilon(N-m\varepsilon\sigma))$. The Schur complement of $\Delta$ gives $\det\hat K_{\mathrm{new}}=\det\Delta\,\det\big(\hat K_\varepsilon+\varepsilon^2(\one^\top\Delta^{-1}\one)\beta\delta^\top\big)$, which is the second form; the identity $\det(M+uv^\top)=\det M+v^\top\operatorname{adj}(M)u$ turns it into the first, which therefore holds for every $\varepsilon>0$. As $\varepsilon\to0$, $A_i\to A_i^0$, so $\sigma$, $\beta$ and $\delta$ stay bounded and $\hat K_\varepsilon$ tends to the reduced matrix $\hat K$ of the original economy at $p^0$; the bracket tends to $N\det\hat K\ne0$, so $\det\hat K_{\mathrm{new}}$ has the sign of $\det\hat K$ for all small $\varepsilon>0$.
\end{proof}

The admissible range of $\varepsilon$ depends on the economy. For the economy of Proposition~\ref{prop:counter} below, with $m=1,2,3$ added goods, $\varepsilon=10^{-6}$ and $\varepsilon=10^{-8}$ keep $\det\hat K<0$, while $\varepsilon=1/1000$ does not for $m=2,3$; both forms of the lemma agree exactly with a direct computation (\prog{pairwise_necessity/schur_formula_check.py}).

\begin{proposition}[Pairwise necessity]\label{prop:pairnec}
Let $n\ge2$, and let $\mathcal V_1,\dots,\mathcal V_n$ be classes as in Corollary~\ref{cor:two}, each containing $\log$ and closed under positive scaling. If $1/R_g+1/R_h<1$ for some $g\ne h$, then some $n$-good economy with components in these classes has a regular equilibrium of index $-1$, and hence multiple equilibria.
\end{proposition}
\begin{proof}
Relabel so that $(g,h)=(1,2)$, and take, as in the proof of Corollary~\ref{cor:two}, the two-agent economy of Theorem~\ref{thm:nec} on goods $1$ and $2$, with its equilibrium prices $(1,\pi)$ (no change of units is needed). Scale each agent's utility by a positive constant so that its marginal utility of income at this equilibrium is $1$; the classes are closed under positive scaling. Add goods $3,\dots,n$ as in Lemma~\ref{lem:add}, with $N=2$ and $m=n-2$; the component $\varepsilon\log x$ lies in every class. Here $\hat K_\varepsilon=\kappa_\varepsilon$ is a scalar, with $\kappa_\varepsilon=\sum_ia_{i2}(A_i-a_{i2}+T_{i2})/A_i$, and the lemma gives
\[
\det\hat K=\varepsilon^{n-2}\,2^{n-3}\Big[\big(2-(n-2)\varepsilon\sigma\big)\kappa_\varepsilon+(n-2)\varepsilon\beta\delta\Big].
\]
As $\varepsilon\to0$, $\kappa_\varepsilon\to\kappa$, the (negative) two-good value of $K_{22}$. Since $0<\beta<2$, every $\varepsilon$ with $(n-2)\varepsilon\sigma\le1$ and $\kappa_\varepsilon+2(n-2)\varepsilon|\delta|<0$ gives $\det\hat K<0$, and all sufficiently small $\varepsilon$ qualify. Lemma~\ref{lem:minus} completes the proof.
\end{proof}

\begin{theorem}[One unrestricted good]\label{thm:onefree}
Under Assumption~\ref{A1}, suppose there is a good $s$ such that $r_{ig}(x)\le1$ for all $i$, all $g\ne s$ and all $x>0$; the components for good $s$ are unrestricted. Then at every equilibrium, with $s$ as numeraire, $\hat K$ has negative off-diagonal entries and a positive, strictly dominant diagonal by columns. Hence every eigenvalue of $\hat K$ has positive real part, every equilibrium is regular with index $+1$, and the equilibrium is unique.
\end{theorem}
\begin{proof}
By Lemma~\ref{lem:jac}, for $g\neq h$,
\[
K_{gh}=\sum_i\frac{a_{ig}}{A_i}\big(T_{ih}-a_{ih}\big),\qquad T_{ih}-a_{ih}=e_{ih}\Big(1-\frac1{r_{ih}}\Big)-p_h\omega_{ih}.
\]
For $h\ne s$ the bracket is at most $-p_h\omega_{ih}\le0$. Pick an agent $i_0$ with $\omega_{i_0h}>0$. Then $K_{gh}\le-(a_{i_0g}/A_{i_0})p_h\omega_{i_0h}<0$ for every $g\ne h$, including $g=s$. At an equilibrium the column sums of $K$ vanish (Lemma~\ref{lem:jac}), so for $h\ne s$,
\[
K_{hh}=\sum_{g\ne h}|K_{gh}|=\sum_{g\ne h,s}|K_{gh}|+|K_{sh}|>\sum_{g\ne h,s}|K_{gh}| .
\]
By Gershgorin's theorem applied to the columns of $\hat K$, every eigenvalue $\lambda$ satisfies $|\lambda-K_{hh}|<K_{hh}$ for some $h$, so $\mathrm{Re}\,\lambda>0$ and $\det\hat K>0$. Lemma~\ref{lem:z}(c) gives uniqueness.
\end{proof}

The sign pattern says that raising the price of any good other than $s$ raises the demand for every other good, $s$ included: separable components with RRA at most $1$ make the goods $g\ne s$ gross substitutes for all other goods, whatever the curvature of the components for $s$. The price of $s$ is never moved, so its curvature never enters. Once this sign pattern is established, the rest is the classical column-dominance argument for gross substitutes (Arrow and Hurwicz, 1958; Arrow, Block and Hurwicz, 1959); the contribution of Theorem~\ref{thm:onefree} is only the observation that one good's curvature never enters. Theorem~\ref{thm:onefree} is sharp: by Proposition~\ref{prop:pairnec}, if $R_s=\infty$, no other good may have $R_g>1$.

\paragraph{Between the endpoints: positive definiteness fails.} Theorems~\ref{thm:main} and \ref{thm:onefree} prove~\eqref{eq:pair} sufficient at its two extreme points. Between them, with three or more goods, the symmetric part of $\hat K$ can be indefinite even though~\eqref{eq:pair} holds. Take three goods with $R_1=R>2$ and $R_2=R_3=R/(R-1)$, and three agents. Agent $1$ is endowed with good $1$ and buys one unit of good $2$; agent $2$ is endowed with good $2$ and buys one unit of good $3$; agent $3$ is endowed with good $3$ and buys one unit of good $1$. Each agent also consumes one unit of its own good, with a component whose RRA $\delta$ is small, and buys the other good at the bound $R_g$ (each agent's share of the third good is taken to be $0$; with a share of $10^{-9}$ the computed signs are the same). As $\delta\to0$, $y^\top Ky$ tends to $\sum_{\text{edges}}(1/R_{\text{bought}}-\tfrac12)(y_{\text{bought}}-y_{\text{sold}})^2$. At $y=(0,1,2)$ this equals $(\tfrac12-\tfrac1R)(1+1-4)<0$. Meanwhile $\det\hat K$ tends to $(1-b_1)(1-b_2)(1-b_3)+b_1b_2b_3=(R-1)/R^2>0$, with $b_g=1/R_g$. (A direct computation from Lemma~\ref{lem:jac} gives both limits; \prog{three_goods/cycle_example.py}.) So the quadratic form $y^\top Ky$ with the identity weighting cannot certify uniqueness between the endpoints. This does not rule out other weightings: for every $\delta>0$ the two diagonal entries and the determinant of the $2\times2$ matrix $\hat K$ are positive (same program), so $\hat K$ is diagonally stable, that is, $P\hat K+\hat K^\top P$ is positive definite for some positive diagonal $P$; but one diagonal entry is of order $\delta$, and in the limit $\hat K=\begin{pmatrix}(R-2)/R&1/R\\-(R-1)/R&0\end{pmatrix}$ has a zero diagonal entry, so $P\hat K+\hat K^\top P$ is positive definite for no positive diagonal $P$. The next theorem uses a weighting that depends on the direction $y$.

\paragraph{A flow form of the Jacobian.} Write $w_i=a_i/A_i$ (a point of the simplex with $w_{ig}>0$), let $\theta_i$ be agent $i$'s endowment value shares, and set
\[
u_i=w_i\circ(\one-r_i)+\Big(\sum_m r_{im}w_{im}\Big)\theta_i ,\qquad u_i\cdot\one=1 .
\]
Since $T_i/A_i=r_i\circ w_i-(\sum_mr_{im}w_{im})\theta_i$, Lemma~\ref{lem:jac} reads
\begin{equation}\label{eq:flow}
K_i=A_i\big[\mathrm{diag}(w_i)-w_iu_i^\top\big],\qquad T_i=A_i(w_i-u_i).
\end{equation}
For vectors $y,z,c\in\mathbb R^n$ let $F_i=z^\top K_iy+c\cdot T_i$. At an equilibrium $\sum_iF_i=z^\top Ky$ for every $c$. For an agent endowed with good $k$ only ($\theta_i=\delta_k$), a direct computation from~\eqref{eq:flow} gives, with $\bar z=z\cdot w_i$,
\begin{equation}\label{eq:F}
\frac{F_i}{A_i}=\mathrm{Cov}_{w_i}(z,y)-\sum_{m\neq k}r_{im}w_{im}\big[\bar z\,(y_k-y_m)+c_k-c_m\big],
\end{equation}
where $\mathrm{Cov}_w(z,y)=\sum_gw_gz_gy_g-(z\cdot w)(y\cdot w)=\tfrac12\sum_{g,h}w_gw_h(z_g-z_h)(y_g-y_h)$. The RRA of the endowed good does not enter. $F_i$ is multi-affine: it is affine in $\theta_i$, and for fixed $\theta_i$ it is affine in the vector $r_i$ (the term $(\sum_mr_{im}w_{im})\theta_i$ is bilinear, so $F_i$ is not jointly affine in $(\theta_i,r_i)$). A function of this kind on a product of a simplex and a box that is nonnegative at the vertices is nonnegative everywhere, so it suffices to check single-good endowments and $r_{im}\in\{0,R_m\}$: for $S\subseteq\{m\neq k\}$, let $G_{k,S}(w)$ be the right side of~\eqref{eq:F} with $r_m=R_m$ for $m\in S$ and $r_m=0$ otherwise. The value $r_m=0$ is a limit, not an admissible RRA; it is used only as a vertex of the box $[0,R_m]$.

\begin{theorem}[Three goods: the pairwise condition is exact]\label{thm:three}
Let $n=3$ and suppose Assumption~\ref{A1} holds with $1/R_g+1/R_h\ge1$ for all $g\ne h$. Then at every equilibrium $\det\hat K>0$ and $K_{gg}>0$ for every $g$. Consequently every equilibrium is regular with index $+1$, the equilibrium is unique, and it is locally asymptotically stable under the t\^atonnements of Corollary~\ref{cor:stab} for every choice of positive speeds.
\end{theorem}
\begin{proof}
\emph{Reduction.} Order the goods so that $R_s=\max_gR_g$. If $R_s=\infty$, the other bounds are at most $1$ and Theorem~\ref{thm:onefree} applies. Otherwise let $p=\max\{R_s,2\}$ and $q=p/(p-1)\in(1,2]$. The pairwise condition gives $R_g\le q$ for the two goods $g\ne s$ (if $R_s\le2$, all bounds are at most $2=q$). So it suffices to treat the bounds $(p,q,q)$ with $p\ge2$, and we write $\nu=q-1=1/(p-1)$ and call the two other goods $a$ and $b$.

\emph{Certificate.} Let $y$ be nonconstant. Since $K\one=0$, and since $y$ and $\one-y$ give $Ky$ and $-Ky$, we may normalise $y$ to take values in $[0,1]$ with minimum $0$ and maximum $1$, and replace $y$ by $\one-y$ if $y_s=0$. Then either $y_s=1$, or $0<y_s<1$ and the goods $a,b$ take the values $1$ and $0$. Up to naming $a$ and $b$, two cases remain. Coordinates are listed in the order $(s,a,b)$.
\begin{itemize}
\item \emph{$s$ extreme:} $y=(1,t,0)$ with $t\in[0,1]$. Take $z=(1,\nu t,0)$ and $c=-(1,t^2,0)/p$.
\item \emph{$s$ in the middle:} $y=(t,1,0)$ with $t\in[0,1]$. Take $z=y$ and $c=-\big(t^2,\,1+(p-2)(1-t),\,0\big)/p$.
\end{itemize}
In both cases $z$ is a monotone transform of $y$; in the first it compresses the two goods with bound $q$ by the factor $\nu=q-1$ relative to the special good, a weighted form $z=S(y-y_b\one)$ with $S=\mathrm{diag}(1,\nu,\nu)$. Homogenising with $\sum_gw_g=1$, each $G_{k,S}$ becomes a quadratic form in $(w_s,w_a,w_b)$. Table~\ref{tab:cert} in the Appendix lists all $24$ forms. For $t\in[0,1]$ and $p\ge2$ every coefficient is nonnegative, with two exceptions. In the second case, $G_{s,\{a,b\}}$ contains the square $\nu\big((1-t)w_a-tw_b\big)^2$, whose cross term is negative; the table lists it as a square, so it is nonnegative. In the first case, $G_{a,\{s,b\}}$ contains $-pt(1-t)\nu\,w_sw_b$. That form is $(1-t)(p-1-t)w_s^2-pt(1-t)\nu w_sw_b+\nu t^2w_b^2$ plus nonnegative terms, and the binary quadratic is positive semidefinite because $4(p-1)(p-1-t)-p^2(1-t)=(p-2)(3p-2)+t(p-2)^2\ge0$. Hence $G_{k,S}\ge0$ on the simplex, and so $F_i\ge0$ for every agent.

\emph{Strictness.} For $w$ in the interior of the simplex, the table shows $G_{s,S}(w)>0$ for every $S$ in the first case, and $G_{a,S}(w)>0$ for every $S$ in the second case (each such form has a positive coefficient on $w_sw_b$, $w_aw_b$ or $w_b^2$). Write $F_i=A_i\sum_k\theta_{ik}F^{(k)}_i$, where $F^{(k)}_i$ is the value of the right side of~\eqref{eq:F} for an endowment in good $k$ only. Each $F^{(k)}_i$ is affine in $r_i$ on the box and nonnegative at its vertices, so $F^{(k)}_i\ge0$; and $F^{(s)}_i$ (first case) or $F^{(a)}_i$ (second case) is positive at all vertices, hence positive. So every agent with $\theta_{is}>0$ (first case) or $\theta_{ia}>0$ (second case) has $F_i\ge A_i\theta_{is}F^{(s)}_i>0$, respectively $F_i\ge A_i\theta_{ia}F^{(a)}_i>0$. Some agent owns a positive amount of each good, so $z^\top Ky=\sum_iF_i>0$ at every equilibrium. Hence $Ky\neq0$ for every nonconstant $y$; if $\hat K\hat y=0$ then $Ky=0$ for $y=(0,\hat y)$, because $\one^\top K=0$ at equilibrium makes the numeraire row redundant, so $\hat K$ is nonsingular. This step is purely algebraic: it applies to every \emph{equilibrium configuration}, that is, any data $(A_i>0,\ w_i$ in the open simplex, $r_i$ in the box with positive entries, $\theta_i)$ with $\sum_iT_i=0$ and every good owned by some agent, whether or not the data come from an economy. (They always do, by the CRRA realization in Appendix~C, but the proof does not use this.)

\emph{Sign.} Deform the equilibrium configuration by $r_{ig}(\tau)=\tau r_{ig}+(1-\tau)$, $\tau\in[0,1]$, keeping expenditures $e_i$ and endowments fixed. Markets still clear (the $T_i$ do not depend on $r$), $a_i(\tau)=e_i/r_i(\tau)$ stays positive and continuous, and since $p,q\ge1$ the bounds $(p,q,q)$ still hold, so each deformed configuration is an equilibrium configuration in the sense above and by the previous step $\det\hat K(\tau)\neq0$ for every $\tau$. At $\tau=0$ every RRA equals $1$, and the argument of Theorem~\ref{thm:onefree} gives $\det\hat K(0)>0$. By continuity, $\det\hat K(1)>0$.

\emph{Diagonal and stability.} The direction $y=\delta_s$ is the first case with $t=0$, where $z=y$; the direction $y=\delta_a$ is the second case with $t=0$, where again $z=y$ (the certificate of that case applies to it directly). So $K_{gg}=\delta_g^\top K\delta_g>0$ for each $g$. For every positive diagonal $\Lambda$, the $2\times2$ matrix $\Lambda\hat K$ has positive trace and positive determinant, so both its eigenvalues have positive real part and $\dot q=-\Lambda\hat Kq$ is asymptotically stable. The same holds for $M=\hat D^{-1}\hat K\hat D^{-1}$, which also has positive diagonal and positive determinant. Uniqueness follows from Lemma~\ref{lem:z}(c).
\end{proof}

The certificate was found numerically, by solving the linear programs described in Appendix~C for three goods over a grid of directions and reading off the optimal $(z,c)$; that search is not part of the published programs, and the proof does not depend on it. All $24$ forms are rederived symbolically from Lemma~\ref{lem:jac} and the flow form, compared with Table~\ref{tab:cert}, and the signs of their coefficients are checked by computer algebra (\prog{three_goods/certificate_forms.py} and \prog{three_goods/certificate_signs.py}). The weighting $z(y)$ depends on the direction, which is how the proof avoids the failure of positive definiteness shown above. Theorem~\ref{thm:three}, Proposition~\ref{prop:pairnec} and Corollary~\ref{cor:two} together give the exact good-by-good frontier for $n\le3$: for classes as in Corollary~\ref{cor:two}, every economy with at most three goods has a unique equilibrium if and only if $1/R_g+1/R_h\ge1$ for all pairs. The next result shows that this description stops at three goods.

\begin{proposition}[Pairwise sufficiency fails with four goods]\label{prop:counter}
There is an exchange economy with four goods and seven agents, satisfying Assumption~\ref{A1} with CRRA components, in which:
\begin{itemize}
\item every component for good $1$ has RRA at most $6$;
\item every component for goods $2$, $3$ and $4$ has RRA at most $1.195$;
\item prices $p=\one$ form a regular equilibrium with $\det\hat K=-0.003846\ldots<0$.
\end{itemize}
These bounds give $1/R_g+1/R_h\ge1/6+1/1.195>1$ for every pair, yet the economy has at least three equilibria: besides $p=\one$, of index $-1$, it has two regular equilibria of index $+1$, at $p\approx(1,\,0.28254,\,0.96243,\,1.25615)$ and $p\approx(1,\,10.7775,\,1.09655,\,0.55551)$. For every $n\ge4$, adding $n-4$ goods as in Lemma~\ref{lem:add} gives an $n$-good economy with the same bounds and an equilibrium of index $-1$.
\end{proposition}
\begin{proof}
The economy is listed in Table~\ref{tab:counter}. Agent $i$ has components $u_{ig}(x)=\beta_{ig}x^{1-r_{ig}}/(1-r_{ig})$, with $\beta_{ig}=x_{ig}^{r_{ig}}$ so that every marginal utility equals $1$ at the listed consumption, and its endowment consists of a single good. At $p=\one$ every agent's first-order conditions and budget hold, and markets clear exactly. The determinant of $\hat K$ from Lemma~\ref{lem:jac} was computed in exact rational arithmetic from the exact data of Table~\ref{tab:exact} (\prog{four_goods/counterexample_exact.py}); a central finite-difference Jacobian of the actual excess demand in $60$-digit arithmetic agrees with it to $20$ digits (\prog{four_goods/counterexample_equilibria.py}). The two further equilibria are certified by the interval Newton test of Krawczyk (1969) in the ten unknowns $\log p_2,\log p_3,\log p_4$ and $\log\mu_1,\dots,\log\mu_7$: on a box of radius $10^{-30}$ around each, the Krawczyk image lies in the interior of the box, so the box contains exactly one solution of the equilibrium equations, and ball arithmetic encloses $\det\hat K$ on the box in $[0.0094033054161848\pm10^{-16}]$ and $[0.0208904784168967\pm10^{-16}]$ respectively; for instance $p_4\in0.555514897092493490\pm10^{-18}$ at the second (\prog{four_goods/counterexample_equilibria.py}). We do not claim that the list of equilibria is complete. The last statement follows from Lemma~\ref{lem:add}: every $\mu_i$ equals $1$ at $p=\one$, and the added components $\varepsilon\log x$ have RRA $1$, within both bounds.
\end{proof}

\begin{table}[t]
\centering\small
\begin{tabular}{@{}cccc@{}}
\toprule
agent & endowment & consumption $(x_1,x_2,x_3,x_4)$ & RRA $(r_1,r_2,r_3,r_4)$\\
\midrule
1 & $33.002$ of good 1 & $(1.0\mathrm{e}{-8},\ 1.20\mathrm{e}{-6},\ 25.668,\ 7.3338)$ & $(0.01,\,1.195,\,1.195,\,1.195)$\\
2 & $3.9706$ of good 1 & $(1.0\mathrm{e}{-8},\ 0.88235,\ 1.19\mathrm{e}{-6},\ 3.0882)$ & $(0.01,\,1.195,\,1.195,\,1.195)$\\
3 & $2.4513$ of good 3 & $(2.2293,\ 0.22200,\ 1.0\mathrm{e}{-8},\ 1.20\mathrm{e}{-6})$ & $(6,\,1.195,\,0.01,\,1.195)$\\
4 & $4.1732$ of good 2 & $(1.1044,\ 3.0687,\ 3.70\mathrm{e}{-5},\ 3.70\mathrm{e}{-5})$ & $(6,\,0.01,\,1.195,\,1.195)$\\
5 & $8.40\mathrm{e}{-6}$ of good 2 & $(6.0\mathrm{e}{-6},\ 1.0\mathrm{e}{-8},\ 1.20\mathrm{e}{-6},\ 1.20\mathrm{e}{-6})$ & $(6,\,0.01,\,1.195,\,1.195)$\\
6 & $26.175$ of good 3 & $(23.217,\ 3.59\mathrm{e}{-5},\ 2.9573,\ 3.59\mathrm{e}{-5})$ & $(6,\,1.195,\,0.01,\,1.195)$\\
7 & $20.818$ of good 4 & $(10.422,\ 1.24\mathrm{e}{-4},\ 1.24\mathrm{e}{-4},\ 10.396)$ & $(6,\,1.195,\,1.195,\,0.01)$\\
\bottomrule
\end{tabular}
\caption{The economy of Proposition~\ref{prop:counter}, rounded; the exact rational data are in Table~\ref{tab:exact} (Appendix~B). Prices are $\one$, and each agent's endowment is in a single good.}\label{tab:counter}
\end{table}

The economy combines three kinds of agent. Agents $1$ and $2$, endowed with good $1$, buy two of goods $2$--$4$ at RRA equal to the bound $1.195$. Agents $4$ to $7$, endowed with one of goods $2$--$4$, buy good $1$ at RRA $6$: agent~$4$ spends about a quarter of its budget on good $1$, agent~$7$ about half, and agents~$5$ and $6$ most of it ($71$ and $89$ percent). Agent~$3$ sells good $3$ for good $1$ and a little of good $2$. At the index $-1$ equilibrium, $y\approx(0,-1,-0.03,0.20)$ spans the nearly null direction: the special good sits between the non-special goods, two below and one above, a configuration that cannot occur with three goods. The example is fragile: the scale-free statistic $\det\hat K/\det\hat S$, with $\hat S$ the reduced substitution matrix $\sum_i(\mathrm{diag}(a_i)-a_ia_i^\top/A_i)$, is about $-1.25\times10^{-4}$; the negative eigenvalue of $\hat K$ is $-0.00112$, against $0.59$ and $5.81$ for the others; and some consumption shares are of order $10^{-8}$.

\paragraph{How far inside the pairwise frontier?} For $n\ge3$ and $p\ge2$, let $q^*(p,n)$ be the supremum of the $q\ge1$ such that every $n$-good economy satisfying Assumption~\ref{A1} with $R_1\le p$ and $R_g\le q$ for $g\ge2$ has a unique equilibrium. Theorem~\ref{thm:onefree} gives $q^*(p,n)\ge1$, Theorem~\ref{thm:three} and Proposition~\ref{prop:pairnec} give $q^*(p,3)=p/(p-1)$, and Proposition~\ref{prop:counter} gives $q^*(6,n)\le1.195$ for every $n\ge4$.

The structure of the example suggests a reduced family built from limit agent types (endowed good not consumed, or own share tending to $1$). Good $0$ has bound $p$ and goods $1,2,3$ bound $q$. Agent type $A$ is endowed with good $0$ and buys goods $2,3$ at RRA $q$ with weights $(\alpha,1-\alpha)$; type $B$ is endowed with good $0$ and buys goods $1,3$ with weights $(\beta,1-\beta)$; type $C$ is endowed with good $2$ and buys good $0$ at RRA $p$ and good $1$ at RRA $q$ with weights $(\gamma,1-\gamma)$; and types $D_g$, $g=1,2,3$, are endowed with good $g$, consume almost only good $g$ and buy good $0$ at RRA $p$. Market clearing fixes the volumes of the $D_g$, and $\det\hat K$ is a rational function whose denominator is $p^3$ and whose numerator is a homogeneous cubic in the masses of $A$, $B$, $C$ with coefficients polynomial in $(\alpha,\beta,\gamma,p,q)$ (\prog{four_goods/family_threshold.py}). Let $q_{\mathrm{fam}}(p)$ be the value of $q$ at which all six partial derivatives of this numerator with respect to the masses and the weights vanish (with masses summing to $1$), so that the numerator has a critical point with value $0$. Solving these equations by Newton's method in $60$-digit arithmetic, continued in $p$ from $p=3$, gives the values below; at each solution the Hessian in the masses and weights is positive definite, so a local minimum of $\det\hat K$ over the family reaches $0$ there. These are high-precision numerical values: we do not prove that $\det\hat K\ge0$ throughout the family for $q<q_{\mathrm{fam}}(p)$.
\begin{center}\small
\begin{tabular}{@{}cccccc@{}}
\toprule
$p$ & $p/(p-1)$ & $q_{\mathrm{fam}}(p)$ & its gap & certified $q_c$ & gap at $q_c$\\
\midrule
$3$ & $1.5$ & $1.495905$ & about $0.27\%$ & $1.4959073158$ & ${}\ge0.27\%$\\
$4$ & $1.3333$ & $1.326610$ & about $0.50\%$ & $1.3266115106$ & ${}\ge0.50\%$\\
$6$ & $1.2$ & $1.191488$ & about $0.71\%$ & $1.1914902009$ & ${}\ge0.70\%$\\
\bottomrule
\end{tabular}
\end{center}
Here the gap is $1-q(p-1)/p$. Numerically, among the values of $p$ computed, the family's gap is largest, about $0.77$ percent, for $p$ between $9$ and $10$, and it appears to vanish to second order as $p\downarrow2$: the ratio of the gap in percent to $(p-2)^2$ lies between $0.68$ and $0.86$ for $p=2.2$, $2.1$, $2.05$ (same program). For $p=3$, $4$ and $6$, the value $q_{\mathrm{fam}}(p)$, recomputed to $110$ digits, is a root to that precision of an integer polynomial of degree $9$ that is irreducible over the rationals; the polynomials were found by an integer-relation search, so this is numerical evidence, not a proof, that $q_{\mathrm{fam}}(p)$ is algebraic of degree $9$. For $p=3$ the polynomial is $2048q^9-9984q^8+5409q^7+27520q^6-21114q^5-35856q^4+28440q^3+13338q^2-5994q-3888$.

The bounds on $q^*$ rest on actual economies. Making the family interior has a specific scaling. Let $\varepsilon$ be the share of good $0$ in a $D_g$ agent's curvature-weighted spending. Market clearing then gives the $D_g$ types masses of order $1/\varepsilon$, so the perturbations of the $D_g$ types that make every consumption interior (shares and RRA values in place of the limits $0$) must be $o(\varepsilon)$, not $O(\varepsilon)$. Appendix~C gives two such constructions and the rational parameters used, taken from the critical points at $p=3,4,6$ and placed at $q_c=q_{\mathrm{fam}}(p)+2\times10^{-6}$, rounded to ten decimals. For each $p$ and each construction (one economy with $\varepsilon=10^{-7}$, two with $\varepsilon=10^{-8}$ and $10^{-9}$), exact rational arithmetic shows that the economy satisfies Assumption~\ref{A1} with $R_0\le p$ and $R_g\le q_c$ for $g=1,2,3$, that unit prices are an equilibrium, and that $\det\hat K<0$ there (\prog{four_goods/family_interior_exact.py}, which also confirms the determinant by a finite-difference Jacobian of the actual excess demand). By Lemma~\ref{lem:minus} each of these economies has multiple equilibria, and by Lemma~\ref{lem:add}, since every $\mu_i=1$ at unit prices, so do economies with any number of further goods. Hence, for every $n\ge4$,
\begin{gather*}
q^*(3,n)\le1.4959073158<1.4959074,\qquad q^*(4,n)\le1.3266115106<1.3266116,\\
q^*(6,n)\le1.1914902009<1.1914903,
\end{gather*}
so the critical bound lies at least $0.27$, $0.50$ and $0.70$ percent inside the pairwise frontier. We have no closed form for $q_{\mathrm{fam}}$ or $q^*$, and we have not proved that the family is extremal or that $q^*(p,n)$ depends on $n$ beyond $4$ (the sequel, Atashbar, 2026, shows that it does).

\section{Stability and monotonicity}
\begin{corollary}[Local stability]\label{cor:stab}
Under the hypotheses of Theorem~\ref{thm:main}, Theorem~\ref{thm:two} or Theorem~\ref{thm:onefree}, hold the price of a numeraire good $s$ fixed (in Theorem~\ref{thm:onefree}, the unrestricted good). Then every equilibrium is locally asymptotically stable under the t\^atonnement $\dot p_g=\lambda_gz_g(p)$, $g\ne s$, for every choice of speeds $\lambda_g>0$. The same holds for $\tfrac{d}{dt}\log p_g=\lambda_gp_gz_g(p)$, $g\neq s$.
\end{corollary}
\begin{proof}
The linearizations are $-\Lambda M$ with $M=\hat D^{-1}\hat K\hat D^{-1}$, and $-\Lambda\hat K$, respectively, where $\Lambda=\mathrm{diag}(\lambda)$. Under Theorem~\ref{thm:main}, $\hat K$ and $M$ have positive definite symmetric parts, so they are D-stable: with $V(q)=q^\top\Lambda^{-1}q$, along the linearized flow $\dot V=-2q^\top Mq<0$ (Enthoven and Arrow, 1956). Under Theorem~\ref{thm:onefree}, $\Lambda\hat K$ is similar to $\hat K\Lambda$, and $\Lambda M$ is similar to $\hat K\hat D^{-1}\Lambda\hat D^{-1}$. Multiplying $\hat K$ on the right by a positive diagonal matrix rescales its columns, which preserves the sign pattern and the strict column dominance used in Theorem~\ref{thm:onefree}, so all eigenvalues have positive real parts. With two goods, $\hat K=K_{22}>0$ is a positive scalar. Only local stability is claimed.
\end{proof}

The uniform bound also controls the market away from equilibrium.

\begin{proposition}[Own-price monotonicity at every price]\label{prop:cpy}
Under Assumption~\ref{A1} with $r_{ig}\le2$ for all $i$, $g$ and $x$, at every $p\gg0$ and for every good $g$,
\[
-p_g^2\frac{\partial z_g}{\partial p_g}=K_{gg}>\tfrac12\,p_gz_g(p).
\]
In particular, $z_g(p)\ge0$ implies $\partial z_g/\partial p_g<0$.
\end{proposition}
\begin{proof}
By~\eqref{eq:Q}, $K_{gg}=\sum_iQ_i(\delta_g)=\sum_i\tilde Q_i(\delta_g;T_i)+\tfrac12\sum_iT_{ig}$, and $\sum_iT_{ig}=p_gz_g$. Lemma~\ref{lem:key} holds at any prices and gives $\tilde Q_i\ge0$. Equality would require $a_{ig}/A_i=(\delta_g)_k\in\{0,1\}$ for some $k$, which is impossible since $0<a_{ig}<A_i$.
\end{proof}

Chen, Paparas and Yannakakis (2017, ``CPY'') call a market non-monotone at a price vector if, for some good, excess demand is nonnegative there and its derivative with respect to that good's own price is strictly positive. They show that, for a family of utilities that admits such a market at a rational price vector and meets further conditions on encoding and computability, approximating equilibria of markets that mix traders from the family with linear traders is PPAD-hard, and they apply this to CES utilities with any fixed rational $\rho<-1$, that is, RRA above $2$. So for CES the dividing line at RRA $2$ between CMPV's polynomial-time algorithms and PPAD-hardness is already known. Proposition~\ref{prop:cpy} extends the monotone side beyond CES: no market built from separable Inada components with RRA at most $2$ is non-monotone in this sense, at any price. Conversely, take the economy of Theorem~\ref{thm:nec} with $x_1^*=x_2^*=1$, $u(x)=-1/x$, $v$ CRRA with a rational coefficient $r>2$, and rational $\alpha$ and $M$ satisfying~\eqref{eq:negK}. It is non-monotone at the rational price $(1,1)$, where excess demand is exactly zero, so separable families with one component above $2$ meet the non-monotonicity hypothesis; we have not checked their remaining encoding conditions for such families. For contrast, Chen, Dai, Du and Teng (2009) show PPAD-hardness for additively separable piecewise-linear concave utilities, whose kinks are points of unbounded local curvature. Whether equilibria of separable economies with RRA at most $2$ can be computed in polynomial time, as CMPV show for CES in this range, remains open.

\section{Discussion}
\paragraph{Why conjugate exponents?} With two goods, the correction $c\sum_iT_{i2}$ must work both for an agent who sells good $1$ and for one who sells good $2$. The first requires $c\le1/R_2$ and the second $c\ge1-1/R_1$, so the two bounds must be conjugate. In Lemma~\ref{lem:key}, the uniform correction $\tfrac12\sum T_gy_g^2$ corresponds to $c=\tfrac12$. With many goods, one correction must work along every direction $y$ and against every cycle of trade at once. With three goods a direction-dependent weighting still suffices (Theorem~\ref{thm:three}); with four, pairwise conjugacy no longer does (Proposition~\ref{prop:counter}). In the four-good example, the special good sits, in the nearly null direction, between non-special goods on both sides with two on one side, which three goods cannot provide. We conjecture that this configuration is necessary for a failure of the pairwise condition, but we have not proved it.

\paragraph{Open questions.} (i) The exact frontier for fixed $n\ge4$: what is the critical bound $q^*(p,n)$, and is the family of Section~\ref{sec:specific} extremal? The sequel (Atashbar, 2026) shows that $q^*$ does depend on $n$ beyond $4$ (for example $q^*(6,19)\le1.156<1.19148\le q^*(6,4)$), determines its limit as $n\to\infty$, and, with the upper bounds of Section~\ref{sec:specific}, brackets $q^*(3,4)$ and $q^*(6,4)$ to within $1.1\times10^{-4}$ and $1.1\times10^{-5}$. (ii) Non-separable utilities: is there a Mitjushin--Polterovich-type curvature coefficient whose bound of $2$ gives uniqueness for arbitrary endowments? (iii) Production and incomplete markets. (iv) Computation: can equilibria of separable economies with RRA at most $2$ be computed in polynomial time?

\section*{Appendix A: the three-good certificate}
Table~\ref{tab:cert} lists the forms $G_{k,S}$ of the proof of Theorem~\ref{thm:three}, homogenised with $\sum_gw_g=1$. Coordinates are $(w_s,w_a,w_b)$, $\nu=1/(p-1)$, $\phi=(1-t)(p-1-t)$; only nonzero coefficients are shown. For $S=\emptyset$ the form is $\mathrm{Cov}_w(z,y)$ for every $k$. Every form was rederived from Lemma~\ref{lem:jac} and the flow form~\eqref{eq:flow}, without using~\eqref{eq:F}, and compared with the table (\prog{three_goods/certificate_forms.py}); after multiplication by $(p-1)^2$ and the substitution $p=2+P$, $t=a/(a+b)$, $22$ of the $24$ forms have only nonnegative coefficients as polynomials in $(w,P,a,b)$, and the two exceptions are handled as in the proof (\prog{three_goods/certificate_signs.py}).

\begin{table}[h]
\centering\footnotesize
\begin{tabular}{@{}p{1.4cm}p{6.5cm}p{7.5cm}@{}}
\toprule
& $s$ extreme: $y=(1,t,0)$, $z=(1,\nu t,0)$ & $s$ in the middle: $y=(t,1,0)$, $z=y$\\
\midrule
$S=\emptyset$ & $\nu\phi\,w_sw_a+w_sw_b+\nu t^2w_aw_b$ & $(1-t)^2w_sw_a+t^2w_sw_b+w_aw_b$\\
$k=s,\{a\}$ & $w_sw_b+\nu^2\phi\,w_a^2+\nu w_aw_b$ & $t^2w_sw_b+\nu(1-t)^2w_a^2+\nu t(p-2+t)w_aw_b$\\
$k=s,\{b\}$ & $\nu\phi\,w_sw_a+\nu^2((p-1)t^2-pt+p-1)w_aw_b+\nu w_b^2$ & $(1-t)^2w_sw_a+\nu\phi\,w_aw_b+\nu t^2w_b^2$\\
$k=s,\{a,b\}$ & $\nu^2\phi\,w_a^2+\nu^2(p(2-t)-2)w_aw_b+\nu w_b^2$ & $\nu\big((1-t)w_a-tw_b\big)^2$\\
$k=a,\{s\}$ & $\phi\,w_s^2+t^2w_sw_b+\nu t^2w_aw_b$ & $(p-1)(1-t)^2w_s^2+((p-2)(1-t)+1)w_sw_b+w_aw_b$\\
$k=a,\{b\}$ & $\nu\phi\,w_sw_a+\nu\phi\,w_sw_b+(p-2)\nu^2t^2w_aw_b+\nu t^2w_b^2$ & $(1-t)^2w_s(w_a+w_b)+\nu(p-2)(1-t)w_aw_b+\nu((p-2)(1-t)+1)w_b^2$\\
$k=a,\{s,b\}$ & $\phi\,w_s^2-pt(1-t)\nu\,w_sw_b+(p-2)\nu^2t^2w_aw_b+\nu t^2w_b^2$ & $(p-1)(1-t)^2w_s^2+p(1-t)w_sw_b+\nu(p-2)(1-t)w_aw_b+\nu((p-2)(1-t)+1)w_b^2$\\
$k=b,\{s\}$ & $(p-1)w_s^2+\nu t^2w_sw_a+\nu t^2w_aw_b$ & $(p-1)t^2w_s^2+((p-2)t+1)w_sw_a+w_aw_b$\\
$k=b,\{a\}$ & $w_sw_a+w_sw_b+\nu^2t^2w_a^2$ & $t^2w_s(w_a+w_b)+\nu((p-2)t+1)w_a^2+\nu(p-2)t\,w_aw_b$\\
$k=b,\{s,a\}$ & $(p-1)w_s^2+pt\nu\,w_sw_a+\nu^2t^2w_a^2$ & $(p-1)t^2w_s^2+pt\,w_sw_a+\nu((p-2)t+1)w_a^2+\nu(p-2)t\,w_aw_b$\\
\bottomrule
\end{tabular}
\caption{The forms $G_{k,S}$ for the certificate of Theorem~\ref{thm:three}; $c$ as in the proof.}\label{tab:cert}
\end{table}

\section*{Appendix B: exact data for Proposition~\ref{prop:counter}}
Agent $i$ has value vector $a_i=\sigma_i\hat a_i$, RRA $r_i$ (CRRA components), consumption $x_{ig}=r_{ig}a_{ig}$ at prices $\one$, and endowment $\sum_gx_{ig}$ units of its home good. The same data are in the file \prog{data/four_good_economy.json} of the programs.
\begin{table}[h]
\centering\tiny
\begin{tabular}{@{}cclll@{}}
\toprule
$i$ & home & $\hat a_i$ & $r_i$ & $\sigma_i$\\
\midrule
1 & 1 & $(\frac{1}{1000000},\,\frac{1}{1000000},\,\frac{21478661}{1000000},\,\frac{6136761}{1000000})$ & $(\frac{1}{100},\,\frac{239}{200},\,\frac{239}{200},\,\frac{239}{200})$ & $\frac{5806962923873689452845}{5806652885463606350944}$ \\
2 & 1 & $(\frac{1}{1000000},\,\frac{147693}{200000},\,\frac{1}{1000000},\,\frac{2584629}{1000000})$ & $(\frac{1}{100},\,\frac{239}{200},\,\frac{239}{200},\,\frac{239}{200})$ & $\frac{5805913413833883017307}{5806652885463606350944}$ \\
3 & 3 & $(\frac{18567}{50000},\,\frac{18567}{100000},\,\frac{1}{1000000},\,\frac{1}{1000000})$ & $(6,\,\frac{239}{200},\,\frac{1}{100},\,\frac{239}{200})$ & $\frac{6077305003303862071}{6073904691907538024}$ \\
4 & 2 & $(\frac{23009}{125000},\,\frac{306865883}{1000000},\,\frac{31}{1000000},\,\frac{31}{1000000})$ & $(6,\,\frac{1}{100},\,\frac{239}{200},\,\frac{239}{200})$ & $1$ \\
5 & 2 & $(\frac{1}{1000000},\,\frac{1}{1000000},\,\frac{1}{1000000},\,\frac{1}{1000000})$ & $(6,\,\frac{1}{100},\,\frac{239}{200},\,\frac{239}{200})$ & $1$ \\
6 & 3 & $(\frac{3869529}{1000000},\,\frac{3}{100000},\,\frac{11829361}{40000},\,\frac{3}{100000})$ & $(6,\,\frac{239}{200},\,\frac{1}{100},\,\frac{239}{200})$ & $1$ \\
7 & 4 & $(\frac{1736981}{1000000},\,\frac{13}{125000},\,\frac{13}{125000},\,\frac{9517627267}{9155477})$ & $(6,\,\frac{239}{200},\,\frac{239}{200},\,\frac{1}{100})$ & $1$ \\
\bottomrule
\end{tabular}
\caption{Exact rational data of the economy of Proposition~\ref{prop:counter}.}\label{tab:exact}
\end{table}

\section*{Appendix C: CRRA realization, search method and interior four-good economies}
\emph{CRRA realization.} By~\eqref{eq:flow}, each $K_i$ and $T_i$ is affine in agent $i$'s endowment shares, so an agent with a mixed endowment contributes to $K$ and to $\sum_iT_i$ exactly what a convex combination of agents with the same consumption and single-good endowments would. Every equilibrium configuration (expenditures $e_{ig}>0$, RRA values $r_{ig}>0$ at consumption, and endowment value shares $\theta_i$ that clear markets, with every good owned) is realized at unit prices by an economy with CRRA components: take $x_{ig}=e_{ig}$, $u_{ig}(x)=e_{ig}^{r_{ig}}x^{1-r_{ig}}/(1-r_{ig})$ (and $e_{ig}\log x$ if $r_{ig}=1$), and $\omega_i=E_i\theta_i$. Then $u_{ig}'(x_{ig})=1$, so the first-order conditions hold with $\mu_i=1$ at $p=\one$; the budgets hold; demand is unique because utility is strictly concave; $\sum_iT_i=0$ gives market clearing; and $\sum_i\omega_i\gg0$ because every good is owned. The RRA of $u_{ig}$ is the constant $r_{ig}$, so the bounds of the configuration are the bounds of the economy.

\emph{Search method.} Fix bounds $R$ and a finite set $\mathcal T$ of single-good agent types $j$ (weights $w$, home good $k$, RRA $r_m\in\{0,R_m\}$, the value $0$ standing for a limit), each with unit mass. The set of aggregate matrices $K$ arising at equilibria from these types is the image of the polyhedral cone $\Lambda=\{\lambda\in\mathbb R^{\mathcal T}_+:\sum_j\lambda_jT_j=0\}$ under $\lambda\mapsto\sum_j\lambda_jK_j$. For a direction $y\notin\mathrm{span}(\one)$, Gordan's alternative applied to the vectors $(K_jy,T_j)$ gives: either some $\lambda\in\Lambda$ with $\sum_j\lambda_j\mathrm{Var}_{w_j}(y)=1$ has $\sum_j\lambda_jK_jy=0$ (a singular configuration), or there are $z,c\in\mathbb R^n$ with $z^\top K_jy+c\cdot T_j>0$ for every $j\in\mathcal T$, which excludes singularity in direction $y$; the normalisation needs $\mathrm{Var}_{w_j}(y)>0$, which can fail for types whose weights lie on the boundary of the simplex. Maximising $t$ subject to $z^\top K_jy+c\cdot T_j\ge t\,\mathrm{Var}_{w_j}(y)$ over a grid of types, and then minimising the optimal $t$ over directions $y$, is a linear-programming search. We used it, in floating point, to find the certificate of Theorem~\ref{thm:three} and the configurations of Section~\ref{sec:specific}; these searches are not part of the published programs, and no statement of this paper rests on them.

\emph{Interior four-good economies.} Goods are $0,1,2,3$; shares are shares of the curvature-weighted expenditure $a_g=e_g/r_g$ in its total, and the mass of an agent is its total $A$. Types $A$ and $B$ have home good $0$ and masses $A$ and $B$ from Table~\ref{tab:fam}; type $C$ has home good $2$ and mass $1-A-B$. The masses of $D_1,D_2,D_3$ are solved exactly so that goods $1,2,3$ clear.
\begin{itemize}
\item \emph{Construction I} ($\varepsilon=10^{-7}$, $\eta=10^{-14}$). Shares, before normalisation to sum $1$: $A$: $(\varepsilon,\varepsilon,\alpha,1-\alpha)$, RRA $(\eta,q,q,q)$; $B$: $(\varepsilon,\beta,\varepsilon,1-\beta)$, RRA $(\eta,q,q,q)$; $C$: $(\gamma,1-\gamma,\varepsilon,\varepsilon)$, RRA $(p,q,\eta,q)$. $D_g$: share $\varepsilon$ of good $0$ at RRA $p$, share $\varepsilon^2$ of each of the two other goods at RRA $\eta$, and the rest of good $g$ (RRA $\eta$).
\item \emph{Construction II} ($\varepsilon=10^{-8}$ and $10^{-9}$, $\eta=\varepsilon^2$). $A$: shares $(\eta,\eta,\alpha(1-2\eta),(1-\alpha)(1-2\eta))$, RRA $(1,\eta,q,q)$; $B$: $(\eta,\beta(1-2\eta),\eta,(1-\beta)(1-2\eta))$, RRA $(1,q,\eta,q)$; $C$: $(\gamma(1-2\eta),(1-\gamma)(1-2\eta),\eta,\eta)$, RRA $(p,q,1,\eta)$. $D_g$: share $\varepsilon$ of good $0$ at RRA $p$, $\eta$ of each of the two other goods at RRA $\eta$, and the rest of good $g$ at RRA $1$.
\end{itemize}
\begin{table}[h]
\centering\footnotesize
\begin{tabular}{@{}lccc@{}}
\toprule
& $p=3$ & $p=4$ & $p=6$\\
\midrule
$q_c$ & $1.4959073158$ & $1.3266115106$ & $1.1914902009$\\
$A$ & $0.87619650407996$ & $0.88566999955855$ & $0.90279329415451$\\
$B$ & $0.099606638776791$ & $0.093473566426326$ & $0.082608893914599$\\
$\alpha$ & $0.74785047327237$ & $0.75479153420899$ & $0.76775683852509$\\
$\beta$ & $0.25214952672763$ & $0.24520846579101$ & $0.23224316147491$\\
$\gamma$ & $0.79540237083596$ & $0.73758667787076$ & $0.66348320668943$\\
\midrule
mass of $D_1$ (I) & $1.4992\times10^{5}$ & $9.4168\times10^{4}$ & $4.7854\times10^{4}$\\
mass of $D_2$ (I) & $3.0502\times10^{6}$ & $2.0451\times10^{6}$ & $1.2698\times10^{6}$\\
mass of $D_3$ (I) & $1.4731\times10^{6}$ & $9.5425\times10^{5}$ & $5.4231\times10^{5}$\\
\midrule
$\det\hat K$, I, $\varepsilon=10^{-7}$ & $-2.2655\times10^{-10}$ & $-2.5465\times10^{-10}$ & $-1.4491\times10^{-10}$\\
$\det\hat K$, II, $\varepsilon=10^{-8}$ & $-8.3038\times10^{-10}$ & $-4.7746\times10^{-10}$ & $-2.0899\times10^{-10}$\\
$\det\hat K$, II, $\varepsilon=10^{-9}$ & $-8.9011\times10^{-10}$ & $-4.9911\times10^{-10}$ & $-2.1502\times10^{-10}$\\
\bottomrule
\end{tabular}
\caption{Parameters of the interior four-good economies (exact decimals; $A$, $B$, $\alpha$, $\beta$, $\gamma$ are the critical points of the family rounded to $14$ significant digits) and the exact values of $\det\hat K$ at unit prices, rounded. The data are in \prog{data/four_good_family_points.json}.}\label{tab:fam}
\end{table}
Every share and every RRA value is positive, the RRA values respect the bounds $p$ on good $0$ and $q_c$ on goods $1,2,3$ (in particular $\eta,1\le q_c$), every good is owned, all masses are positive and all markets clear exactly; by the CRRA realization each configuration is an economy satisfying Assumption~\ref{A1} with an equilibrium at unit prices, which is regular with index $-1$.

\section{How this work was carried out}\label{sec:how}

{\sloppy The modeling work in this paper was carried out by the author with the use of Claude Fable~5.2 (Anthropic) inside his own AI modeling tool, Economic Modeling Studio (``The Studio''), \url{https://github.com/tatashbar/Economic-Modeling-Studio}, under the author's direction and step-by-step guidance. The author chose the problem, directed the work at each stage, decided which results to pursue and set the standards of verification. Under that direction the theorems, the certificate, the examples and the first version of the text and programs were obtained with Claude Fable~5.2; separate checks, also made with Claude Fable~5.2, covered the proofs, the programs, the exact data and the credits to earlier work, and led to corrections (the exact bound on $K_{22}$ per unit of trade, the lemma on added goods, certified enclosures of the further equilibria of the four-good economy, the interior four-good economies with their data, corrected credits to earlier work, and corrected numbers and wording). The author has read the statements of the results and followed the overall structure of the proofs, but has not checked every argument line by line. The line-by-line verification was delegated to separate AI-assisted checks of the arguments, with corrections where needed. The author is responsible for the content and for any errors. The results have not yet been peer reviewed.\par}

\textbf{Status of the claims:} Proved in the text: Lemmas~\ref{lem:z}, \ref{lem:minus} and~\ref{lem:jac}, Theorems~\ref{thm:two} and~\ref{thm:nec}, Corollary~\ref{cor:two}, the bound on $K_{22}$ per unit of trade in Section~\ref{sec:two}, Lemma~\ref{lem:key}, Theorem~\ref{thm:main}, Lemma~\ref{lem:add}, Proposition~\ref{prop:pairnec}, Theorem~\ref{thm:onefree}, Corollary~\ref{cor:stab}, Proposition~\ref{prop:cpy}, the two remarks and the CRRA realization of Appendix~C. Proved with symbolic identities that a program checks: Theorem~\ref{thm:three}, whose proof uses the $24$ forms of Table~\ref{tab:cert} and the signs of their coefficients (\prog{three_goods/certificate_forms.py}, \prog{three_goods/certificate_signs.py}); the limits and signs in the trade-cycle example of Section~\ref{sec:specific} (\prog{three_goods/cycle_example.py}). The algebra of Sections~3 to~5 is proved in the text and also checked by \prog{identities/symbolic_checks.py}. Certified by exact rational arithmetic: the equilibrium $p=\one$ of Proposition~\ref{prop:counter} and its determinant (\prog{four_goods/counterexample_exact.py}), the interior four-good economies and the bounds on $q^*(p,n)$ (\prog{four_goods/family_interior_exact.py}), and the instances of Lemma~\ref{lem:add} for that economy (\prog{pairwise_necessity/schur_formula_check.py}). Certified by interval arithmetic (python-flint): the two further equilibria of Proposition~\ref{prop:counter} and their indices (\prog{four_goods/counterexample_equilibria.py}) and the sign changes at the three equilibria of the numerical illustration in Section~\ref{sec:two} (\prog{two_goods/bump_example.py}). Computed in floating point or high-precision arithmetic only: the values $q_{\mathrm{fam}}(p)$, the size and location of the family's largest gap, its behaviour as $p\downarrow2$ and the degree-$9$ polynomials (\prog{four_goods/family_threshold.py}); the eigenvalues, nearly null direction and $\det\hat K/\det\hat S$ of the four-good economy (computed from its exact matrix) and the spending shares quoted after Table~\ref{tab:counter}; the sampling in \prog{two_goods/k22_infimum.py}; and the linear-programming searches of Appendix~C, which are not published and on which nothing rests. Quoted and not proved here: the index theorem and Debreu's regularity theorem (Dierker, 1972; Varian, 1975; Mas-Colell, Whinston and Green, 1995), the stability argument of Enthoven and Arrow (1956), Gershgorin's theorem, the Krawczyk test (Krawczyk, 1969) and the results of the works cited in Section~1. Open: the exact frontier $q^*(p,n)$ for fixed $n\ge4$, whether the family of Section~\ref{sec:specific} is extremal, the conjecture of Section~8, and questions (ii) to (iv) there; that $q^*$ depends on $n$, and its limit as $n\to\infty$, are shown in the sequel (Atashbar, 2026), which is not part of this paper. Version~1.1 adds the footnote to the title and the references to the sequel in the introduction, in Section~\ref{sec:specific}, in the open questions and in this paragraph; no statement or proof has changed.

\textbf{Earlier work:} The gross-substitutes route and the RRA-$1$ bound for separable utilities are due to Arrow and Hurwicz (1958), Arrow, Block and Hurwicz (1959), Dana (1993) and Hens and Loeffler (1995). Loi and Matta (2023) prove uniqueness for utilities $u_H(x)+\beta_iu_H(y)$ with a common HARA function ($a>0$, $b\ge0$) and $\gamma\in(1,I/(I-1)]$, $I$ the number of impatience types (their Theorem~1, ``a unique regular equilibrium''), and with two agents for $\gamma\in(1,2]$ (their Corollary~10); Theorem~\ref{thm:two} contains their case $b=0$, the results otherwise do not nest, and Remark~\ref{rem:corner} explains why its example does not contradict their theorem. The ordered-endowment results are due to Geanakoplos and Walsh (2018) and Loi and Matta (2026); the collinear-endowment bound $4$ to Mitjushin and Polterovich (1978), with the extension of Dana (1995); connectedness of the equilibrium set and polynomial-time computation for CES utilities with exponents $\rho_i\in[-1,0)$ that may differ across traders, the counterpart of RRA in $(1,2]$ constant across goods, to CMPV (their Section~5 and Proposition~1), building on Codenotti, Pemmaraju and Varadarajan (2005); hardness for $\rho<-1$ to CPY. What this paper adds: the uniform bound $2$ for any separable Inada utilities, with curvature that varies with consumption and across goods and may fall below $1$, arbitrary (not collinear) endowments and any number of goods, with uniqueness, regularity, index $+1$ and stability (for CES utilities, uniqueness in place of the connected set of equilibria of CMPV); the two-good conjugate frontier with pointwise necessity; the three-good frontier; and the failure of the pairwise condition with four goods. For the following works we rely on their stated results, or on the accounts of them in Loi and Matta (2023) and Toda and Walsh (2024), and have not checked their proofs: Codenotti, Pemmaraju and Varadarajan (2005), CPY (whose definitions are described in our words), Geanakoplos and Walsh (2018), Mitjushin and Polterovich (1978), Dana (1995), Quah (1997, 2000), Gim\'enez (2022), Won (2023), Chipman (2010), Loi and Matta (2024, 2026) and Wang (2026); the credit to Milleron rests on the title of Dana (1995). References to CMPV are to an author's version of the conference paper, those to Toda and Walsh (2017) to the SSRN version of 7 June 2016, where the question is an unnumbered remark after their Proposition~1 (Loi and Matta, 2023, cite it as Remark~1), and those to Toda and Walsh (2024) to the arXiv preprint; the published versions may differ.

{\sloppy\textbf{Programs and saved outputs:} The programs are written in Python~3.11 and are at \url{https://github.com/tatashbar/curvature-bounds-unique-equilibrium}, in the folder \texttt{code}; each is run from the repository root with \texttt{python3 -I -B code/<folder>/<name>.py} and needs some of \texttt{numpy}, \texttt{sympy}, \texttt{mpmath} and \texttt{python-flint}. \prog{identities/symbolic_checks.py} checks the algebra of Sections~3 to~5. \prog{two_goods/k22_infimum.py} samples two-agent configurations and evaluates the limiting sequence of Section~\ref{sec:two}; \prog{two_goods/bump_example.py} checks the numerical illustration. \prog{three_goods/certificate_forms.py} and \prog{three_goods/certificate_signs.py} rederive and sign-check the certificate; \prog{three_goods/cycle_example.py} computes the trade-cycle example. \prog{pairwise_necessity/schur_formula_check.py} checks Lemma~\ref{lem:add} on the four-good economy. \prog{four_goods/counterexample_exact.py} and \prog{four_goods/counterexample_equilibria.py} check Proposition~\ref{prop:counter}; \prog{four_goods/family_threshold.py} computes the family's thresholds; \prog{four_goods/family_interior_exact.py} checks the interior economies. The data of Appendices~B and~C are in \texttt{code/data} as JSON files. The file \texttt{code/README.md} gives the command and run time of each program; the saved outputs are in \texttt{code/outputs}. The proofs establish the results; the programs check the computed statements.\par}

\end{document}